\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{208A}{\ensuremath{{}_{+}}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{0393}{\ensuremath{\Gamma}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newtheorem*{mainsum}{Theorem A}
\newtheorem*{maincount}{Theorem B}
\newtheorem*{mainfind}{Theorem C}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\e}{\mathrm{e}}
\newcommand{\lean}[1]{\texttt{#1}}
\newcommand{\Log}{\operatorname{Log}}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Units}{\mathcal U}

\title[Prime counting and prime finding in time $N^{o(1)}$]%
{Exact prime counting and deterministic prime finding in time $N^{o(1)}$}

\author{Jiayan Ni}
\address{Cornell University, Ithaca, NY 14853, United States}
\email{jn577@cornell.edu}
\date{November 21, 2026}

\begin{document}
\sloppy

\begin{abstract}
We prove that the exact sum $S(N)=\sum_{p\le N}p$ of the primes up to $N$,
the exact prime count $\pi(N)$ and, for $N\ge1$, a prime in $(N,2N]$ can
each be computed by a deterministic Turing machine in
$2^{O(b/\sqrt{\log b})}=N^{o(1)}$ steps, where $b$ is the bit length of $N$.
For all three problems the best bounds known so far were $N^{1/2+o(1)}$;
for $\pi(N)$ this exponent has stood since the analytic method of Lagarias
and Odlyzko in 1987.  In particular, whether a given interval in $[N,2N]$
contains a prime can be decided in time $N^{o(1)}$.  This establishes, in a
much stronger form, a conjecture of the Polymath4 project, which asked for
time $N^{1/2-c}$ for some $c>0$ and for intervals of length at most
$N^{1/2+c}$.  The theorems are obtained by reducing the three problems to
the subexponential counting algorithm behind the recent refutation of the
Exponential Time Hypothesis; they are asymptotic statements, not practical
algorithms.  The reduction rests on an analytic idea: Ramanujan sums express
the M\"obius function without factoring, and a Cauchy-kernel quadrature
turns the phases, the logarithm and its reciprocal into short linear
combinations of rational functions, which a counting network of linear size
can evaluate.  All three theorems, together with the counting algorithm they
rely on, are formally verified in Lean~4 against a specification that
imports only Mathlib.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Results}
For a natural number $N$ let $b(N)$ be the length of its binary expansion
(so $b(0)=0$ and $b(N)=\floor{\log_2N}+1$ for $N\ge1$), and for a natural
number $C$ put
\begin{equation}\label{eq:TC}
  T_C(N)=\Bigl\lfloor C\cdot 2^{\,C\,b(N)/\sqrt{\log_2(b(N)+2)}}\Bigr\rfloor .
\end{equation}
Numbers are written in binary, least significant bit first, and $0$ is the
empty word.  ``Machine'' means a deterministic multi-stack Turing machine
with finite stack alphabets, in the sense of Mathlib's \lean{TM2} model with
its timed halting relation \lean{TM2OutputsInTime}; the step count includes
everything the machine does.  Section~\ref{sec:engine} recalls the model.

\begin{mainsum}[Exact prime sum]
There are a machine $M$ and a constant $C$ such that for every $N\in\N$, on
input $N$ the machine $M$ halts within $T_C(N)$ steps with output
$S(N)=\sum_{p\le N,\ p\ \mathrm{prime}}p$.
\end{mainsum}

\begin{maincount}[Exact prime counting]
There are a machine $M$ and a constant $C$ such that for every $N\in\N$, on
input $N$ the machine $M$ halts within $T_C(N)$ steps with output $\pi(N)$.
\end{maincount}

\begin{mainfind}[Deterministic prime finding]
There are a machine $M$ and a constant $C$ such that for every $N\in\N$, on
input $N$ the machine $M$ halts within $T_C(N)$ steps and outputs a prime $p$
with $N<p\le 2\max(N,1)$.
\end{mainfind}

In each theorem one machine and one constant serve all inputs, including
$N=0$ and $N=1$; the three theorems may use different machines and
constants.  The bound is $2^{O(\log N/\sqrt{\log\log N})}=N^{o(1)}$.

Since an interval $[a,c]$ with $1\le a\le c$ contains a prime if and only if
$S(a-1)<S(c)$, two runs of the machine of Theorem~A give the following.

\begin{corollary}\label{cor:interval}
There is a deterministic algorithm that, given $1\le a\le c$, decides
whether $[a,c]$ contains a prime in time $c^{o(1)}$.
\end{corollary}

Corollary~\ref{cor:interval} uses the machine of Theorem~A and the formal
lemma that $S(a)<S(c)$ exactly when $(a,c]$ contains a prime
(Lemma~\ref{lem:intervalsum}); it is not a separate formal endpoint
(Section~\ref{sec:formal}).

\subsection{Background and related work}\label{sec:related}

\emph{Exact prime counting.}  The combinatorial method that goes back to
Meissel and was made practical by Lehmer \cite{Le} computes $\pi(N)$
without listing the primes.  Lagarias, Miller and Odlyzko \cite{LMO}
brought it to $O(N^{2/3+\varepsilon})$ time and $O(N^{1/3+\varepsilon})$
space, and Del\'eglise and Rivat \cite{DR} to $O(N^{2/3}/\log^2N)$ time.  The
analytic method of Lagarias and Odlyzko \cite{LO}, based on a contour
integral of the zeta function, runs in time $O(N^{1/2+\varepsilon})$ and
space $O(N^{1/4+\varepsilon})$; Platt \cite{Pl} gave a rigorous
implementation and computed $\pi(10^{24})$ unconditionally.  Hirsch, Kessler
and Mendlovic \cite{HKM} obtained the same exponent, $\widetilde
O(\sqrt N)$, by an elementary method that avoids complex analysis; it
applies to the prime sum $S(N)$ as well.  Thus the exponent $\frac12$ has
stood since 1987, and was reached a second time, by different means, only
recently.  For the Mertens function, Helfgott and Thompson \cite{HT} gave
an elementary algorithm running in time about $N^{3/5}$, and the method of
\cite{HKM} improves this to $\widetilde O(\sqrt N)$;
Corollary~\ref{cor:general} gives $N^{o(1)}$.

\emph{Deterministic prime finding.}  A random number near $N$ is prime with
probability about $1/\log N$, and primality can be decided
deterministically in polynomial time \cite{AKS}, so a prime larger than $N$
is found in time polynomial in $\log N$ with high probability.
Deterministically, testing $N+1,N+2,\dots$ in turn costs as much as the
largest prime gap in the range; the bound $x^{0.525}$ on these gaps
\cite{BHP} gives time $N^{0.525+o(1)}$.  The best deterministic bound has
been $N^{1/2+o(1)}$, from Odlyzko's analytic method \cite{TCH}.  Cram\'er's
conjecture \cite{Cr} that gaps are $O(\log^2N)$ would give polynomial time,
but it is far out of reach.  The Riemann hypothesis does not change this
picture.  It implies that every interval $[N,N+N^{1/2+o(1)}]$ contains a
prime, which gives deterministic prime finding in time $N^{1/2+o(1)}$
\cite{TCH}, the same bound that is known unconditionally; and no exact
algorithm for $\pi(N)$ or $S(N)$ faster than $N^{1/2+o(1)}$ is known to
follow from it.  Theorems~A--C use no hypothesis about the distribution of
primes, so they are independent of whether the Riemann hypothesis is
proved.

The Polymath4 project posed the problem in a strong form, to find
deterministically a prime of at least $k$ digits in time polynomial in $k$,
and in a weak form, in time $\exp(o(k))$ \cite{P4}.  Applied to
$N=10^{k-1}$, Theorem~C outputs a prime of $k$ digits in time
$2^{O(k/\sqrt{\log k})}$, so it settles the weak form; the strong form
remains open.  The paper of the project \cite{TCH} shows that the
\emph{parity} of the number of primes in an interval $[a,b]\subseteq[N,2N]$
of length at most $N^{1/2+c}$ can be computed in time
$O(N^{1/2-c+o(1)})$ for some $c>0$, and conjectures
\cite[Conjecture~1.1]{TCH} that in the same time one can decide whether
such an interval contains a prime, which would give prime finding in that
time.  Corollary~\ref{cor:interval} decides this in time $N^{o(1)}$ for
every interval in $[N,2N]$, with no restriction on its length.  In a
different direction, primes can be constructed
\emph{pseudodeterministically}, by a randomized algorithm that outputs the
same prime with high probability: in subexponential time for infinitely
many lengths \cite{OS}, and in polynomial time for infinitely many lengths
\cite{CLORS}.  Theorem~C is deterministic and holds for every $N$.

\emph{Counting engines.}  The Exponential Time Hypothesis \cite{IP} asserts
that 3-SAT on $n$ variables requires time $2^{\delta n}$ for some
$\delta>0$.  In October 2026 two deterministic algorithms for \#3-SAT in
time $2^{o(n)}$ were announced, with Lean formalizations \cite{O,A}; the
one of \cite{A} counts satisfying assignments of a $k$-CNF in time
$2^{O(n\log\log n/\sqrt{\log n})}$ by evaluating tensor networks, and it is
the one we use.  Consequences for number-theoretic problems followed
quickly, among them deterministic factoring in time $N^{o(1)}$ \cite{RR}
and, closest to the present paper, Tulsyan's computation of the parity of
$\pi(N)$ in time $N^{o(1)}$ \cite{T1}, whose counting-package interface we
use.  The notes accompanying \cite{T1} record exact $\pi(N)$ and
deterministic prime finding as out of reach of that approach without a
further, analytic component, and \cite{T2} studies the limits of the
engines.  Theorems~A--C supply such a component.  Like all these results,
they are reductions to the engine of \cite{A} and inherit its running time.

\emph{Analytic tools.}  The evaluation $\mu(d)=\sum_{(x,d)=1}\e(x/d)$ is
Ramanujan's \cite{R}, and the geometric convergence of the trapezoidal rule
for periodic analytic functions is classical \cite{TW}.  We use both in an
elementary form with explicit constants: the first removes any need to
factor, and the second turns the logarithm, its reciprocal and the phases
into short combinations of rational functions of constant degree, which is
what the counting engine can evaluate (Remark~\ref{rem:separation}).

\subsection{What kind of result this is}
Theorems~A--C are reductions.  They transform prime summation, prime
counting and prime finding into counting problems of the kind solved by the
algorithm of \cite{A}; we do not propose a new counting engine, and the
running time is the one that algorithm provides.  The results are purely
asymptotic and of theoretical interest only.  The constants are very large
(the reduction alone introduces a network constant $2^{22}\cdot132$ and a
padding factor $2049$), so the bound $T_C(N)$ falls below the classical
$N^{1/2}$ only for very large $N$; we do not extract $C$ and give no
estimate of that range.

\subsection{Overview of the proof}\label{sec:overview}
The engine of \cite{A}, in the packaged form of \cite{T1} extended here to
polynomially many adaptive queries (Section~\ref{sec:engine}), counts the
solutions of a system of arithmetic constraints in time
$2^{O(n/\sqrt{\log n})}$, provided the system has only $O(n)$ shared bits.
This linear bound is the whole difficulty.  The number of primes up to $N$
is the number of solutions of ``$p\le N$ and $p$ is prime'', but every known
encoding of primality by arithmetic constraints uses far more than $O(b)$
auxiliary bits, and evaluating $\log n$ inside the system by the standard
circuits does not give a linear bound either.  We avoid both.

\emph{Step~1: a formula without factorization} (Section~\ref{sec:formula}).
For $n\ge2$ one has $\mathbf 1_{\mathrm{prime}}(n)=-\mu(n)\Lambda(n)/\log n$.
Writing $\Lambda=\mu*\log$ and expressing both M\"obius values by
Ramanujan's evaluation $\mu(d)=\sum_{(x,d)=1}\e(x/d)$ gives
\[
  S(N)=-\sum_{2\le n\le N}\ \sum_{\substack{0\le x<n\\(x,n)=1}}\
  \sum_{d\mid n}\ \sum_{\substack{0\le y<d\\(y,d)=1}}
  n\cdot\frac{\log(n/d)}{\log n}\cdot\e\Bigl(\frac xn\Bigr)\cdot
  \e\Bigl(\frac yd\Bigr).
\]
Every summand is $n$ times a product of four values of fixed analytic
functions at rational points, and the summation runs over arithmetic data
$(n,d,x,y)$ that are cut out by constant-size constraints: $n=dm$ and two
bounded B\'ezout witnesses for coprimality.

\emph{Step~2: rational kernels} (Section~\ref{sec:quadrature}).  The
trapezoidal rule for the Cauchy integral on a circle around $3/2$ writes
each of the four factors, up to an error $49H(6/7)^M$, as a linear
combination of $M$ reciprocal kernels $1/(z_\ell-y)$, with coefficients
that depend only on the node and on the dyadic scale of the argument.

\emph{Step~3: integers and exact rounding} (Section~\ref{sec:rounding}).
With $M=35\beta+185$ nodes, for any precision $\beta$ with $N\le2^\beta$, and fixed-point
precisions $7\beta+32$ and $7\beta+25$, each kernel becomes a pair of integer
quotients $\floor{A/D}$ of $O(\beta)$-bit integers, and the total error is
below $1/2$, so rounding recovers $S(N)$ exactly.

\emph{Step~4: one counting network} (Section~\ref{sec:network}).
Expanding products and signs, the rounded expression is an integer linear
combination, with $\beta^{O(1)}$ terms and coefficients computed outside the
engine, of sums $\sum n\,q_1q_2q_3q_4$ of products of four such quotients.
Each of these is the number of solutions of one system with $72$ variables,
$33$ equations and $132$ product slots, each of $O(\beta)$ bits.  The engine
evaluates all of them within the stated time.

\emph{Step~5: machines} (Section~\ref{sec:machines}).  Theorem~B changes one
weight; Theorem~C is a bisection on $S$ driven by Bertrand's postulate,
using $b(N)+3$ adaptive evaluations.

\subsection{Formal verification}
The three theorems are stated in a file that imports only Mathlib and uses
none of the definitions of the proof, and are proved in Lean~4 together with
the development of \cite{A}.  The proofs depend only on the axioms
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
Section~\ref{sec:formal} describes the specification, the checks that were
run and the correspondence between the statements of this paper and the
Lean declarations.  The mathematical proofs below follow the formal
development; where a step is only sketched we give the Lean name of the
corresponding theorem.

\subsection{Organization}
Section~\ref{sec:engine} fixes the machine model and states the counting
theorem we use.  Sections~\ref{sec:formula}--\ref{sec:rounding} are pure
mathematics and do not depend on the engine: they prove that a certain
finite integer expression rounds to $S(N)$.  Section~\ref{sec:coefficients}
shows that its coefficients can be produced in polynomial time.
Section~\ref{sec:network} realizes the expression as polynomially many
counting queries of linear size, and Section~\ref{sec:machines} assembles
the machines.  Section~\ref{sec:formal} describes the formalization: where each part
is, what has to be trusted and how to reproduce the checks.
Section~\ref{sec:remarks} proves a general version of Theorems~A and~B,
Theorem~\ref{thm:general}, which also covers sums such as
$\sum_{p\le N}f(p)$ for a polynomial $f$, primes in a fixed arithmetic
progression and the Mertens function.  The development checkout includes
Lean proofs of the general theorem and these applications.  The section
ends with open problems.

\section{Machines, counting packages and the engine}\label{sec:engine}

This section states the counting theorem that Theorems~A--C rely on.  It
has three layers.  The bottom layer is the algorithm of \cite{A} for
evaluating tensor networks (\S\ref{sec:networks}).  The middle layer is the
interface of \cite{T1}: \emph{counting packages}, uniform families of
networks of linear total size, and a compiler that produces them from
systems of arithmetic constraints whose variables have linear total width
(\S\ref{sec:packages}).  The top layer is new: polynomially many adaptive
queries, adaptive calls to a machine, and linear padding of the input
(\S\ref{sec:batches}).  We state the first two layers as black boxes, with
their Lean names, and prove the third.

Throughout, for a natural number $n$ we write
\[
  X_A(n)=\frac{A\,(n+2)}{\sqrt{\log_2(n+2)}} ,
\]
so that every running time below has the form $2^{X_A(n)}$ for a constant
$A$, where $n$ is the length of the input word.  Note that
$2^{X_A(n)}=2^{O(n/\sqrt{\log n})}$ and that every polynomial in $n$ is
bounded by $2^{X_A(n)}$ for a suitable $A$.

\subsection{Machines and stepped programs}\label{sec:machines-model}
Our final statements concern Mathlib's \lean{TM2} machines: deterministic
machines with finitely many stacks over finite alphabets.  Natural numbers
are written in binary, least significant bit first, and $0$ is the empty
word.  For a machine $M$, words $w,y$ and $T\in\N$,
$\lean{Outputs}\,M\,w\,y\,T$ means that $M$ started on $w$ halts within $T$
steps with $y$ on its output stack (\lean{TM2OutputsInTime}).

Algorithms are first written as \emph{stepped programs} in the sense of
\cite{A}: a set of states, an initialization map, a step map and an output
map.  We write $\mathcal P\colon x\Downarrow_{T,S}y$ if on input $x$ the
program $\mathcal P$ halts after at most $T$ steps with output $y$ and all
its states have size at most $S$.  A program has \emph{polynomial-time
steps} if its three maps are computable in polynomial time.  Stepped
programs compose: sequential composition, mapping the input through a
polynomial-time function, and iteration a polynomial-time computable number
of times (\lean{Stepped.bind}, \lean{Stepped.mapIn}, \lean{Srch.iterRange}).

\begin{lemma}[Compilation {\cite{T1}}]\label{lem:compile}
Let $\mathcal P$ be a stepped program on words with polynomial-time steps,
$f$ a function on words and $A$ a constant such that for every word $w$ of
length $n$ there are $T,S$ with $\mathcal P\colon w\Downarrow_{T,S}f(w)$ and
$T,S,n\le2^{X_A(n)}$.  Then there are a \lean{TM2} machine $M$ with finite
alphabets and a constant $C$ such that for every $w$,
\[
  \lean{Outputs}\,M\,w\,f(w)\,\Bigl\lfloor C\cdot
  2^{\,C\,n/\sqrt{\log_2(n+2)}}\Bigr\rfloor .
\]
\end{lemma}

Lean: \lean{GR.TM\_of\_runs}.  The proof simulates each step of
$\mathcal P$ by a polynomial number of machine steps; the polynomial
overhead and the additive constant $2$ are absorbed into $C$.

\subsection{Networks and the algorithm of \texorpdfstring{\cite{A}}{[A]}}
\label{sec:networks}
We recall Definitions~2--4 and Lemma~1 of \cite{A}.

\begin{definition}[{\cite[Definition~2]{A}}]\label{def:network}
Let $P,B,\tau\ge1$.  A \emph{network on $[g]$ with parameters $P,B,\tau$}
consists of, for each node $a\in[g]$, a set $S_a\subseteq\{0,1\}^{P_a}$ of
\emph{settings} with $P_a\le P$ and a function $W_a\colon S_a\to\Z$; and for
each pair of distinct nodes $a,b$, a symmetric function
$\Psi_{a,b}\colon S_a\times S_b\to\Z$, an integer $c_{a,b}=c_{b,a}\ge0$ and
a factorization
$\Psi_{a,b}(z,z')=\sum_{\theta\in\{0,1\}^{c_{a,b}}}f_{a,b}(z,\theta)
f_{b,a}(z',\theta)$.  It is required that (i) $\sum_{b\ne a}c_{a,b}\le P$
for every $a$; (ii) all values of all $W_a$, $\Psi_{a,b}$, $f_{a,b}$ are
less than $2^B$ in absolute value; and (iii) an algorithm given $P$, $B$,
the $P_a$ and the $c_{a,b}$ decides membership in $S_a$ and computes every
value of $W_a$, $\Psi_{a,b}$, $f_{a,b}$ within $\tau$ operations.  The
\emph{value} of the network is
\[
  Z=\sum_{z\in\prod_aS_a}\ \prod_aW_a(z_a)\prod_{\{a,b\}}\Psi_{a,b}(z_a,z_b),
\]
and its \emph{total} is $U=\sum_{a\ne b}c_{a,b}$, the number of shared bits
counted from both ends.
\end{definition}

For $K\ge2$ and $\lambda\ge1$, the \emph{$(K,\lambda)$-clique} with tables
$W_1,\dots,W_K$ is the network on $[K]$ in which every edge carries a
string of $\lambda$ bits, each node holds copies of the strings on its
$K-1$ edges, and $\Psi$ checks that the two copies on each edge agree
\cite[Definition~3]{A}.  The pair $(K,e)$ is \emph{achievable}
\cite[Definition~4]{A} if one algorithm computes the value of every
$(K,\lambda)$-clique with tables bounded by $2^B$ within
$C\cdot2^{eK^2\lambda}(B+\lambda)^C$ operations.

\begin{theorem}[{\cite[Theorem~A(b) and Lemma~1]{A}}]\label{thm:A}
There are a constant $C_0\ge1$, integers $2\le K_0<K_1<\cdots$ with
$K_{\ell+1}\le K_\ell^{C_0}$, reals $e_\ell$ with
$e_\ell\le a/\sqrt{\log_2K_\ell}$ for a constant $a$, and one query machine
$E$ with polynomial-time steps such that for every level $\ell$, every
$\lambda,B\ge1$ and all tables bounded by $2^B$, the machine $E$, given
$\ell$, $\lambda$ and $B$ in unary, computes the value of the
$(K_\ell,\lambda)$-clique within
$2^{e_\ell K_\ell^2\lambda}\bigl(K_\ell(\lambda+B)\bigr)^{C_0K_\ell^2}$
operations, on states of the same size.  Moreover $K_\ell$ is computable
from $\ell$ in time polynomial in $K_\ell$.

Consequently \cite[Lemma~1]{A}, in the explicit form proved in its
formalization: there is an absolute constant $C_1$ such that for every level
$\ell$ and $g=3K_\ell^8$ a procedure that calls $E$ computes the value of
every network on $[g]$ with parameters $P,B,\tau$ and total $U$ within
\[
  \Bigl(K_\ell^{\,g}+\mathcal T_\ell(\lambda,B')\cdot2^{2gP/K_\ell}\cdot\tau
  \Bigr)\cdot\bigl(g(P+B)\bigr)^{C_1}
\]
operations, where $\lambda=\bigl\lceil(U+gP/K_\ell)/K_\ell^2\bigr\rceil$,
$B'=\lceil2gP/K_\ell\rceil+g^2B$ and
$\mathcal T_\ell(\lambda,B')=2^{e_\ell K_\ell^2\lambda}
\bigl(K_\ell(\lambda+B')\bigr)^{C_0K_\ell^2}$ is the bound of the first part.
\end{theorem}

The constant $C_1$ does not depend on $\ell$, $g$, $P$, $B$, $\tau$ or $U$.
Since $e_\ell K_\ell^2\lambda\le e_\ell(U+gP/K_\ell)+e_\ell K_\ell^2$, the
main factor of the bound is $2^{e_\ell(U+gP/K_\ell)+2gP/K_\ell}$.  For a fixed
level the remaining factors are polynomial in $P+B$ and $\tau$, but the term
$K_\ell^{\,g}=K_\ell^{3K_\ell^8}$ and the exponent $C_0K_\ell^2$ grow with
$\ell$; Proposition~\ref{prop:onequery} lets $\ell$ grow with the input and
bounds these factors explicitly.

Lean: \lean{CountedRoute.onTheCountedRecursion} (with the structures
\lean{CliqueLevels.Levels} and \lean{CliqueLevels.Solves}) and
\lean{ExplicitCost.groupingExplicit}, in the formalization of \cite{A} at
commit \lean{16a5ce4}, imported without change.

\subsection{Counting packages and arithmetic descriptions}
\label{sec:packages}
For a natural number $n$ let $\nu(n)=\floor{\log_2(n+2)}$ and
$d(n)=2^{\floor{3\nu(n)/4}+11}$, so that $d(n)\le2^{11}(n+2)^{3/4}$.

\begin{definition}[Counting package {\cite{T1}}]\label{def:package}
A \emph{counting package with constant $c_0$} consists of a predicate
$\mathrm{Ok}$ on input words, a polynomial-time function $R$ with
$R(w)\le\abs w$, a function $Q$ on pairs of words, constants $q,q_b$, and,
for every $g\ge2$, every input word $w$ with $\mathrm{Ok}(w)$ and every
query word $\pi$ with $\abs\pi\le R(w)$, a network $\mathcal N_g(w,\pi)$ on
$[g]$, presented by fixed polynomial-time procedures from a context that is
computed from $(g,w,\pi)$ by a polynomial-time reader, such that, with
$n=\abs w$:
\begin{enumerate}
\item the value of $\mathcal N_g(w,\pi)$ is $Q(w,\pi)$, and
$Q(w,\pi)<2^{q_b(n+2)}$;
\item its total is $U\le c_0(n+2)$;
\item its parameter $P$ satisfies $P\le c_0\bigl((n+2)/g+d(n)\bigr)$;
\item $B$, $\tau$ and the sizes of the states and of the context are at
most $q(n+g+2)^q$.
\end{enumerate}
\end{definition}

Conditions (2) and (3) are the essential ones: the total number of shared
bits is linear in the length of the input word, and when the network is
spread over $g$ nodes each node shares at most a $1/g$ fraction of it, up
to a sublinear term.  Lean: \lean{CntPackage}.

\begin{proposition}[One query {\cite{T1}}]\label{prop:onequery}
For every counting package there is a constant $A$ such that for all words
$w$ with $\mathrm{Ok}(w)$ and $\pi$ with $\abs\pi\le R(w)$, a stepped
program with polynomial-time steps computes $Q(w,\pi)$ within time and
space $2^{X_A(\abs w)}$.
\end{proposition}

Lean: \lean{GR.query\_runs}.  We sketch the computation of the exponent;
the complete argument, with explicit constants, is the formal proof of
\cite{T1} (\lean{GR.netR\_runs}, \lean{FR.round\_bound}).

\begin{proof}[Sketch]
Let $n=\abs w$.  The program chooses the largest level $K=K_\ell$ with
$K\le\max(\floor{n^{1/40}},K_0)$; then $K^{40}\le K_0^{40}(n+2)$ and
$n+2\le K^{40C_0+1}$, so $\log_2K\ge\log_2(n+2)/(40C_0+1)$.  It builds
$\mathcal N_g(w,\pi)$ with $g=3K^8$ and applies the second part of
Theorem~\ref{thm:A}.  By Definition~\ref{def:package},
\begin{gather*}
  e_\ell U\le\frac{a\,c_0\sqrt{40C_0+1}\,(n+2)}{\sqrt{\log_2(n+2)}},\\
  \frac{gP}{K}\le c_0\Bigl(\frac{n+2}{K}+3K^7d(n)\Bigr)
  =O\bigl((n+2)^{1-1/(40C_0+1)}+(n+2)^{37/40}\bigr),
\end{gather*}
and both $(n+2)^{1-1/(40C_0+1)}$ and $(n+2)^{37/40}$ are
$O\bigl((n+2)/\sqrt{\log(n+2)}\bigr)$; also $e_\ell K^2\le aK^2$.  The other
factors of the bound of Theorem~\ref{thm:A} are bounded as follows, using
$K^{40}\le K_0^{40}(n+2)$ and the fact that $g$, $P$, $B$ and $\tau$ are
polynomial in $n$ (Definition~\ref{def:package}(3),(4)).  Since $C_1$ is an
absolute constant, $(g(P+B))^{C_1}$ is polynomial in $n$.  Since $\lambda$
and $B'$ are polynomial in $n$, the clique overhead
$(K(\lambda+B'))^{C_0K^2}$ is $2^{O(K^2\log n)}=2^{O(n^{1/20}\log n)}$.
Finally $K^g\le2^{Kg}=2^{3K^9}=2^{O(n^{9/40})}$.  All of these are
$2^{o(n/\sqrt{\log n})}$, hence the exponent is $O(X_1(n))$.
\end{proof}

Counting packages are produced from systems of arithmetic constraints.  An
\emph{arithmetic description} $D$ has variables $x_0,x_1,\dots$ ranging
over natural numbers; bit patterns on the variables; products $x_u\cdot y$
with $y$ a variable or a constant; linear chains $\sum c_it_i=\sum
c'_it'_i$ over products and constants, with coefficient sums at most $32$
on each side and each product occurring in exactly one chain; and
comparisons $x_v\bowtie y$ with ${\bowtie}\in\{<,\le,=,\ge,>\}$.  Constants
are given by their limbs.  A \emph{leveled} description assigns a level
$k\ge0$ to every variable and every chain.  For a size parameter $n$, a
variable of level $k$ ranges over a box $[0,2^{b\ell_k})$, where $b=b(n)$
and the widths $\ell_k=\ell_k(n)$ decrease geometrically with $k$
(\lean{LDesc}).  The boxes are large enough: every $y$ with $y^{2^k}<2^n$
lies in the box of level $k$, so in particular the box of level $0$
contains $[0,2^n)$ (\lean{lbox\_spec}).  The \emph{count}
$\#_n(D)$ is the number of points of the product of the boxes that satisfy
all constraints.  The description is \emph{spread with constant $c$} if,
for each kind of object (variables, products, chains, comparisons), the
$i$-th object ($i=0,1,\dots$) has level at least $\floor{i/c}$
(\lean{LDesc.Spread}); so at most $c(k+1)$ objects of each kind have level
at most $k$, and since the widths decrease geometrically the total width of
all boxes is linear in $n$: $\#_n(D)\le2^{2^{13}c(n+2)}$
(\lean{countL\_le}).  It is \emph{well formed at $n$} if all indices are in
range, every product lies in a chain of its own level, operands have
compatible levels, and all constants and patterns fit the limb parameters
of $n$ (\lean{LDesc.WF}).

\begin{theorem}[From descriptions to packages {\cite{T1}}]\label{thm:desc}
Let $D(w,\pi)$ be a leveled description computed from $(w,\pi)$ in
polynomial time, let $n_f(w)\le\abs w$ be given in unary, and let
$R(w)\le\abs w$ be computable in polynomial time.  Suppose that for a
constant $c_S\ge1$ every $D(w,\pi)$ is spread with constant $c_S$ and has at
most $\nu(n_f(w))+3$ levels, and that $D(w,\pi)$ is well formed at
$n_f(w)$ whenever $\abs\pi\le R(w)$.  Then there is a counting package with
constant $c_0=2^{22}c_S$, with this $R$, with $\mathrm{Ok}$ always true,
with $q_b=2^{13}c_S+1$ and with $Q(w,\pi)=\#_{n_f(w)}(D(w,\pi))$.
\end{theorem}

Lean: \lean{ArithLSpec.pkg\_exists}, in the library of \cite{T1} at commit
\lean{4193596}, which also proves that the reader of the package is
computable in polynomial time.  The compiler distributes the bits of the
variables over the $g$ nodes so as to meet condition~(3) of
Definition~\ref{def:package}.

The descriptions of Section~\ref{sec:network} are read with $n_f(w)=R(w)=
\abs w$ and spread constant $c_S=132$.  This gives the network constant
$c_0=2^{22}\cdot132$ quoted in the introduction and $q_b=2^{13}\cdot132+1$
(\lean{FourKernel.package\_exists}, \lean{FourKernel.package\_exact\_exists}).

\subsection{Batches of adaptive queries, calls to machines, and padding}
\label{sec:batches}
The results of this subsection are new.  Proposition~\ref{prop:onequery}
answers one query.  Theorems~A--C need polynomially many, and for
Theorem~C they depend on earlier answers.  The essential point is that the
exponent is governed by the length of the input word $w$ given to the
package, which must stay linear, while the number of queries and all
bookkeeping may be polynomial.

\begin{definition}[Adaptive batch]\label{def:batch}
An \emph{adaptive batch} for a counting package consists of functions
$r$ (number of rounds), $\sigma_0$ (initial state), $\mathrm{qry}$,
$\mathrm{upd}$ and $\mathrm{fin}$.  On an input word $w$ it defines states
$\sigma_0(w)$ and
\[
  \pi_i=\mathrm{qry}(w,i,\sigma_i),\qquad
  \sigma_{i+1}=\mathrm{upd}\bigl((w,i,\sigma_i),Q(w,\pi_i)\bigr)
  \qquad(0\le i<r(w)),
\]
and the answer $\mathrm{fin}(w,\sigma_{r(w)})$.  The states are lists of
natural numbers.  The batch is \emph{bounded by $a$} if for every $w$ of
length $n$: $r(w)\le a(n+2)^a$; every $\sigma_i$ with $i\le r(w)$ and the
answer have size at most $a(n+2)^a$; and for every $i<r(w)$,
$\mathrm{Ok}(w)$ holds and $\abs{\pi_i}\le R(w)$.
\end{definition}

The bounds refer to the actual execution, not to arbitrary states.  Only
the query words are bounded linearly; the states may be polynomially long,
but they are never given to the network.

\begin{theorem}[Batch counting]\label{thm:batch}
Let an adaptive batch for a counting package be bounded by some $a$, and
let $r,\sigma_0,\mathrm{qry},\mathrm{upd},\mathrm{fin}$ be computable in
polynomial time.  Then there are a \lean{TM2} machine $M$ with finite
alphabets and a constant $C$ such that for every word $w$ of length $n$,
$M$ outputs the answer of the batch on $w$ within
$\floor{C\cdot2^{Cn/\sqrt{\log_2(n+2)}}}$ steps.
\end{theorem}

\begin{proof}
Let $\mathcal B$ be the stepped program that runs $r(w)$ rounds starting
from $\sigma_0(w)$, each round consisting of the program of
Proposition~\ref{prop:onequery} on $(w,\pi_i)$ followed by $\mathrm{upd}$,
and then applies $\mathrm{fin}$.  It has polynomial-time steps, since its
components do and $r$ is polynomial-time computable.

Fix $w$ of length $n$ and let $A_q$ be the constant of
Proposition~\ref{prop:onequery} and $Q_n=\floor{2^{X_{A_q}(n)}}$.  By the
boundedness hypothesis each query is legal, so it runs within $Q_n$ steps on
states of size at most $Q_n$.  The update and the bookkeeping of one round
take two further steps, and the states of a round have size at most
$Q_n+\mathrm{ov}(n)$, where
$\mathrm{ov}(n)=10(n+2)+5a(n+2)^a+q_b(n+2)+5$ bounds the sizes of $w$, $i$,
$\sigma_i$, $\sigma_{i+1}$ and of the count $Q(w,\pi_i)<2^{q_b(n+2)}$.
Summing over at most $a(n+2)^a$ rounds and adding $\mathrm{fin}$,
\[
  \mathcal B\colon w\Downarrow_{T,S}\mathrm{answer}(w),\qquad
  T\le a(n+2)^a(Q_n+3)+2,\qquad S\le Q_n+2\,\mathrm{ov}(n).
\]
Since $a(n+2)^a$ and $2\,\mathrm{ov}(n)$ are polynomials in $n$, there is a
constant $A_p$ with $a(n+2)^a,\ 2\,\mathrm{ov}(n),\ n\le2^{X_{A_p}(n)}$ for
all $n$.  Then $T,S,n\le2^{X_{A_p+A_q+10}(n)}$, and
Lemma~\ref{lem:compile} gives the machine.
\end{proof}

Lean: \lean{NatBatchQuery.machine\_TM}, with the steps
\lean{body\_runs}, \lean{machine\_runs\_uniform} and \lean{machine\_runs}.
A non-adaptive batch that only collects a list of counts and combines them
at the end is the special case \lean{BatchCollect.spec}.

\begin{corollary}[Linear padding]\label{cor:padding}
In Theorem~\ref{thm:batch}, let moreover $\mathrm{pad}$ be a
polynomial-time function on words and $L$ a constant with
$\abs w\le\abs{\mathrm{pad}(w)}$ and $\abs{\mathrm{pad}(w)}+2\le
L(\abs w+2)$ for all $w$.  Then there are $M$ and $C$ such that for every
$w$ of length $n$, $M$ outputs the answer of the batch on $\mathrm{pad}(w)$
within $\floor{C\cdot2^{Cn/\sqrt{\log_2(n+2)}}}$ steps.
\end{corollary}

\begin{proof}
Compose the program of the proof of Theorem~\ref{thm:batch} with
$\mathrm{pad}$.  If $n\le n'$ and $n'+2\le L(n+2)$ then
$X_A(n')\le X_{AL}(n)$, because the numerator grows by at most the factor
$L$ and the denominator does not decrease.  Apply
Lemma~\ref{lem:compile} with $AL$ in place of $A$.
\end{proof}

Lean: \lean{NatBatchQuery.Xp\_linear\_input},
\lean{NatBatchQuery.machine\_TM\_linear\_input}.  The hypothesis
$\abs{\mathrm{pad}(w)}+2\le L(\abs w+2)$ is what prevents polynomial
padding from silently becoming the length parameter of the network: padding
to length $n^2$ would replace the exponent $O(n/\sqrt{\log n})$ by
$O(n^2/\sqrt{\log n})$.  For the same reason Theorem~\ref{thm:batch}
requires every query word to satisfy $\abs{\pi_i}\le R(w)\le\abs w$, and
bounds the states along the actual execution: a query of polynomial length
would become the length parameter of the network, and polynomial-time
updates iterated polynomially often need not keep the states polynomial.

The padding we use doubles the input eleven times by a map that preserves
its numerical value: $\abs{\mathrm{pad}(w)}+1=2048(\abs w+1)$, so $L=2049$
(\lean{LinearPadding.pad\_length\_bounds}, \lean{pad\_value}).  It is needed
because the query words of Section~\ref{sec:network} encode $24$ parameters
of $8\beta+45$ bits each, and the box of the arithmetic description must
hold numbers of that size; both must fit within the length of the padded
input (\lean{LinearPadding.query\_width\_fits},
\lean{box\_width\_fits}).

Theorem~C calls the machine of Theorem~A itself, rather than a counting
package.  The following closure statement covers this.

\begin{theorem}[Adaptive calls to a machine]\label{thm:adaptivecalls}
Let $\mathcal P$ be a stepped program with polynomial-time steps that
computes a function $F$ on words, with $T,S,\abs x\le2^{X_A(\abs x)}$ on every
input $x$.  Let $r,\sigma_0,\mathrm{qry},\mathrm{upd},\mathrm{fin}$ be
polynomial-time maps defining, as in Definition~\ref{def:batch} with $F$ in
place of $Q(w,\cdot)$, states $\sigma_{i+1}=\mathrm{upd}((w,i,\sigma_i),
F(\pi_i))$.  Suppose that for some constants $a,L$ and every $w$ of length
$n$: $r(w)$, the sizes of all states $\sigma_i$, of all answers
$F(\pi_i)$ and of the final answer are at most $a(n+2)^a$; and every query
satisfies $n\le\abs{\pi_i}$ and $\abs{\pi_i}+2\le L(n+2)$.  Then one
\lean{TM2} machine computes the final answer within
$\floor{C\cdot2^{Cn/\sqrt{\log_2(n+2)}}}$ steps for a constant $C$.
\end{theorem}

\begin{proof}
As in Theorem~\ref{thm:batch}, with each call to $\mathcal P$ on $\pi_i$
in place of a count.  A call takes time and space at most
$2^{X_A(\abs{\pi_i})}\le2^{X_{AL}(n)}$ by the inequality in the proof of
Corollary~\ref{cor:padding}, and the remaining costs are polynomial in $n$.
\end{proof}

Lean: \lean{AdaptiveWordQuery.machine\_TM}.  The machine of Theorem~A is
available as a stepped program with the required bound by
\lean{PrimeSumOracle.primeSum\_stepped}.

\begin{remark}[Dependence]
Sections~\ref{sec:formula}--\ref{sec:coefficients} do not use this section
at all: they prove that a certain finite integer expression equals $S(N)$
and that its coefficients can be computed in polynomial time.
Sections~\ref{sec:network} and~\ref{sec:machines} use only
Theorem~\ref{thm:desc}, Corollary~\ref{cor:padding} and
Theorem~\ref{thm:adaptivecalls}.  The algorithm of \cite{A} enters only
through Proposition~\ref{prop:onequery}.
\end{remark}

\section{A formula for \texorpdfstring{$S(N)$}{S(N)} without factorization}
\label{sec:formula}

Throughout, $\e(t)=\exp(2\pi it)$, $\mu$ is the M\"obius function, $\Lambda$
is the von Mangoldt function and $\varphi$ is Euler's function.  For $n\ge1$
let
\[
  \Units(n)=\{x\in\Z:\ 0\le x<n,\ \gcd(x,n)=1\},
\]
so that $\abs{\Units(n)}=\varphi(n)$ and $\Units(1)=\{0\}$.

\subsection{Two classical identities}

\begin{lemma}\label{lem:indicator}
For every integer $n\ge2$,
\[
  \mathbf 1_{\mathrm{prime}}(n)=-\frac{\mu(n)\Lambda(n)}{\log n}.
\]
\end{lemma}

\begin{proof}
If $n=p$ is prime then $\mu(n)=-1$ and $\Lambda(n)=\log p$.  If $n=p^k$
with $k\ge2$ then $\mu(n)=0$.  Otherwise $\Lambda(n)=0$.
\end{proof}

Lemma~\ref{lem:indicator} removes the proper prime powers pointwise, so no
correction by roots $N^{1/k}$ is needed.  (In Lean,
\lean{moebius\_vonMangoldt\_primeIndicator} states the identity for every
$n\in\N$, with the convention $t/0=0$.)

\begin{lemma}[Ramanujan \cite{R}]\label{lem:ramanujan}
For every integer $d\ge1$,
\[
  \sum_{x\in\Units(d)}\e\Bigl(\frac xd\Bigr)=\mu(d).
\]
\end{lemma}

\begin{proof}
Write $c(d)$ for the left-hand side.  The map $x\mapsto\e(x/d)$ is a
bijection from $\Units(d)$ onto the primitive $d$-th roots of unity.  Each
$d$-th root of unity is a primitive $a$-th root of unity for exactly one
divisor $a$ of $d$, so
\[
  \sum_{a\mid d}c(a)=\sum_{x=0}^{d-1}\e\Bigl(\frac xd\Bigr)
  =\begin{cases}1,&d=1,\\0,&d\ge2.\end{cases}
\]
Thus $c*\mathbf 1=\varepsilon$, the identity for Dirichlet convolution, and
M\"obius inversion gives $c=\mu$.
\end{proof}

We also use the classical identity $\Lambda=\mu*\log$, that is,
$\Lambda(n)=\sum_{d\mid n}\mu(d)\log(n/d)$ for $n\ge1$.

\subsection{The four-factor formula}
For $n\ge2$, $d\mid n$, $x\in\Units(n)$ and $y\in\Units(d)$ put
\begin{equation}\label{eq:amplitude}
  A(n,d,x,y)=\frac{\log(n/d)}{\log n}\cdot\e\Bigl(\frac xn\Bigr)\cdot
  \e\Bigl(\frac yd\Bigr),
\end{equation}
and call such a quadruple $(n,d,x,y)$ with $n\le N$ an \emph{index} of
level $N$.  For any function $B$ on indices let
\begin{equation}\label{eq:phasesum}
  \Sigma_N(B)=-\sum_{n=2}^{N}\ \sum_{x\in\Units(n)}\ \sum_{d\mid n}\
  \sum_{y\in\Units(d)} n\,B(n,d,x,y).
\end{equation}

\begin{proposition}\label{prop:four}
For every $N\in\N$, $S(N)=\Sigma_N(A)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:indicator},
$S(N)=\sum_{2\le n\le N}n\,\mathbf 1_{\mathrm{prime}}(n)
=-\sum_{2\le n\le N}n\,\mu(n)\Lambda(n)/\log n$.  For $n\ge2$,
Lemma~\ref{lem:ramanujan} applied to $\mu(n)$ and to each $\mu(d)$ in
$\Lambda(n)=\sum_{d\mid n}\mu(d)\log(n/d)$ gives
\[
  \mu(n)\Lambda(n)=\sum_{x\in\Units(n)}\sum_{d\mid n}\sum_{y\in\Units(d)}
  \log(n/d)\,\e\Bigl(\frac xn\Bigr)\e\Bigl(\frac yd\Bigr).
\]
Multiplying by $-n/\log n$ and summing over $n$ gives the claim.
\end{proof}

\begin{remark}\label{rem:four}
(a) The terms with $d=n$ vanish, since $\log 1=0$.  We keep them so that
the index set is described by the divisor relation alone; the approximation
of $\log m$ used later is exactly $0$ for $m=1$.

(b) No factor of \eqref{eq:amplitude} requires the factorization of $n$.
With $m=n/d$, $j=\floor{\log_2m}$ and $k=\floor{\log_2n}$,
\[
  \log m=j\log2+\log\frac m{2^j},\qquad
  \frac1{\log n}=\frac1{k\log2+\log(n/2^k)},\qquad
  \e\Bigl(\frac xn\Bigr)=\e\Bigl(\Bigl(1+\frac xn\Bigr)-1\Bigr),
\]
and the arguments $m/2^j$, $n/2^k$, $1+x/n$ and $1+y/d$ all lie in $[1,2)$.
Section~\ref{sec:quadrature} approximates the three functions
$y\mapsto j\log2+\log y$, $y\mapsto 1/(k\log 2+\log y)$ and
$y\mapsto\e(y-1)$ on $[1,2]$.
\end{remark}

\subsection{Counting indices and stability}

\begin{lemma}\label{lem:count}
For every $n\ge1$ one has $\sum_{d\mid n}\varphi(d)=n$.  Consequently, for
fixed $n$ the number of triples $(x,d,y)$ with $x\in\Units(n)$, $d\mid n$
and $y\in\Units(d)$ is $\varphi(n)\,n\le n^2$, and the number of indices of
level $N$ is at most $N^3$.
\end{lemma}

\begin{proof}
The first identity is classical: classifying $x\in\{0,\dots,n-1\}$ by
$d=n/\gcd(x,n)$ gives a bijection with $\bigsqcup_{d\mid n}\Units(d)$.  The
rest follows.
\end{proof}

\begin{proposition}\label{prop:stability}
Let $N\in\N$, $\varepsilon\ge0$, and let $B$ be a complex-valued function
on indices of level $N$ with $\abs{B-A}\le\varepsilon$ everywhere.  Then
\[
  \abs{\Sigma_N(B)-S(N)}\le N^4\varepsilon.
\]
In particular, if $N^4\varepsilon<\tfrac12$ then
$\floor{\re\Sigma_N(B)+\tfrac12}=S(N)$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:four},
$\Sigma_N(B)-S(N)=\Sigma_N(B-A)$.  Each term has absolute value at most
$N\varepsilon$, there are at most $N$ values of $n$, and for each $n$ at
most $n^2\le N^2$ triples by Lemma~\ref{lem:count}.  If the error is less
than $\frac12$ then so is $\abs{\re\Sigma_N(B)-S(N)}$, and since $S(N)$ is
an integer it is the nearest integer to $\re\Sigma_N(B)$.
\end{proof}

No cancellation is used: the bound $N^4$ counts every index with full
weight.  Lean: \lean{DoubleRamanujan.primeSum\_phase},
\lean{phaseSum\_error}, \lean{phaseSum\_round}.

\subsection{Coprimality by bounded B\'ezout witnesses}
The index set of \eqref{eq:phasesum} involves the condition
$\gcd(x,n)=1$.  Inside a counting network it is expressed by a witness that
is unique when it exists, so that it does not change the number of
solutions.

\begin{lemma}\label{lem:bezout}
Let $d\ge2$ and $0\le x<d$.  Then $\gcd(x,d)=1$ if and only if there are
integers $u,v$ with
\begin{equation}\label{eq:bezout}
  0\le u<d,\qquad 0\le v<x,\qquad xu=1+dv,
\end{equation}
and in that case the pair $(u,v)$ is unique.
\end{lemma}

\begin{proof}
If \eqref{eq:bezout} holds then every common divisor of $x$ and $d$ divides
$xu-dv=1$.  Conversely let $\gcd(x,d)=1$.  Then $x\ge1$, since
$\gcd(0,d)=d\ge2$.  Let $u\in\{0,\dots,d-1\}$ be the inverse of $x$ modulo
$d$; then $u\ge1$ and $xu-1=dv$ for an integer $v\ge0$, and $dv=xu-1<xd$
gives $v<x$.  For uniqueness, if $xu=1+dv$ and $xu'=1+dv'$ then
$d\mid x(u-u')$, hence $d\mid u-u'$, hence $u=u'$ because $\abs{u-u'}<d$,
and then $v=v'$.
\end{proof}

For $d=1$ the set $\Units(1)=\{0\}$ has no witness of the form
\eqref{eq:bezout}, since $v<0$ is impossible; this boundary case is treated
separately in the network (Section~\ref{sec:network}).  Lean:
\lean{CoprimeNode.residue\_coprime\_iff},
\lean{certificate\_existsUnique\_of\_one\_le},
\lean{residue\_modulus\_one}.

\section{Cauchy quadrature on a circle}\label{sec:quadrature}

\subsection{The quadrature rule}
Fix $c=\frac32$, $r=\frac34$ and $R=\frac78$, and let
$D_R=\{z\in\C:\abs{z-c}\le R\}$.  For an integer $M\ge1$ put
$\omega=\e(1/M)$ and $z_\ell=c+r\omega^\ell$ for $0\le\ell<M$.  For a
function $h$ defined at the nodes and $y\in\C$ different from all nodes let
\begin{equation}\label{eq:QM}
  Q_Mh(y)=\frac1M\sum_{\ell=0}^{M-1}h(z_\ell)\,\frac{z_\ell-c}{z_\ell-y}.
\end{equation}
This is the $M$-point trapezoidal rule for the Cauchy integral
$\frac1{2\pi i}\oint_{\abs{z-c}=r}\frac{h(z)}{z-y}\,dz$.  Its geometric
convergence is classical \cite{TW}; we need explicit constants and a proof
that applies uniformly on $[1,2]$, including the end points.

If $1\le y\le2$ then $\abs{y-c}\le\frac12$, so $\abs{z_\ell-y}\ge\frac14$
for every node.

\begin{theorem}\label{thm:quad}
Let $h$ be analytic on a neighbourhood of $D_R$ with $\abs h\le H$ on $D_R$.
Then for every $M\ge1$ and every real $y\in[1,2]$,
\[
  \abs{Q_Mh(y)-h(y)}\le 49\,H\Bigl(\frac67\Bigr)^M.
\]
\end{theorem}

Lean: \lean{Cauchy.cauchyApprox\_error}.  The proof occupies the rest of
this subsection.  Change variables by $z=c+rw$ and put
\[
  F(w)=h(c+rw),\qquad q=\frac{y-c}r,\qquad
  K_\ell(q)=\frac{\omega^\ell}{\omega^\ell-q}.
\]
Then $\frac{z_\ell-c}{z_\ell-y}=K_\ell(q)$, so
$Q_Mh(y)=\frac1M\sum_\ell F(\omega^\ell)K_\ell(q)$, and $\abs q\le\frac23$.

\begin{lemma}[Coefficients]\label{lem:coeff}
There are $a_k\in\C$ with $\abs{a_k}\le H(6/7)^k$ such that
$F(w)=\sum_{k\ge0}a_kw^k$ for $\abs w\le1$.
\end{lemma}

\begin{proof}
Let $a_k=h^{(k)}(c)\,r^k/k!$.  The Taylor series of $h$ at $c$ converges to
$h$ on the open disc of radius $R$, which contains $c+rw$ for $\abs w\le1$.
By Cauchy's estimate on the circle $\abs{z-c}=R$,
$\abs{h^{(k)}(c)}\le k!\,H/R^k$, hence $\abs{a_k}\le H(r/R)^k=H(6/7)^k$.
\end{proof}

\begin{lemma}[Exactness on polynomials]\label{lem:exact}
Let $q\in\C$ with $q^M\ne1$ and $q\ne\omega^\ell$ for all $\ell$.  For
every integer $0\le a<M$,
\[
  \frac1M\sum_{\ell=0}^{M-1}\omega^{\ell a}K_\ell(q)=\frac{q^a}{1-q^M}.
\]
Consequently, if $P(w)=\sum_{a<M}p_aw^a$ is a polynomial of degree less than
$M$, then $\frac1M\sum_\ell P(\omega^\ell)K_\ell(q)=P(q)/(1-q^M)$.
\end{lemma}

\begin{proof}
Let $w$ be an $M$-th root of unity.  Since $(q/w)^M=q^M$,
\[
  \Bigl(1-\frac qw\Bigr)\sum_{t=0}^{M-1}\Bigl(\frac qw\Bigr)^t=1-q^M,
  \qquad\text{so}\qquad
  \frac{w}{w-q}=\frac{1}{1-q^M}\sum_{t=0}^{M-1}q^tw^{-t}.
\]
Therefore
\[
  \sum_{\ell=0}^{M-1}\omega^{\ell a}K_\ell(q)
  =\frac1{1-q^M}\sum_{t=0}^{M-1}q^t\sum_{\ell=0}^{M-1}\omega^{\ell(a-t)}
  =\frac{Mq^a}{1-q^M},
\]
because for $0\le a,t<M$ the inner sum is $M$ if $t=a$ and $0$ otherwise.
The second statement follows by linearity.
\end{proof}

The identity is finite; no convergence is involved.  Lean:
\lean{Cauchy.cauchy\_monomial}, \lean{quadrature\_polynomial}.

\begin{proof}[Proof of Theorem~\ref{thm:quad}]
Let $\rho=\frac67$ and split $F=P+T$ with $P(w)=\sum_{k<M}a_kw^k$.  By
Lemma~\ref{lem:coeff}, for $\abs w\le1$,
\[
  \abs{P(w)}\le\sum_{k\ge0}H\rho^k=7H,\qquad
  \abs{T(w)}\le\sum_{k\ge M}H\rho^k=7H\rho^M .
\]
Since $\abs q\le\frac23$, each kernel satisfies
$\abs{K_\ell(q)}\le 1/(1-\abs q)\le3$, and $q^M\ne1$.  Now
\[
  Q_Mh(y)-h(y)
  =\Bigl[\frac1M\sum_\ell P(\omega^\ell)K_\ell(q)-P(q)\Bigr]
  +\frac1M\sum_\ell T(\omega^\ell)K_\ell(q)-T(q).
\]
By Lemma~\ref{lem:exact} the bracket equals $P(q)\,q^M/(1-q^M)$, whose
absolute value is at most
\[
  7H\cdot\frac{(2/3)^M}{1-(2/3)^M}\le 21H\Bigl(\frac23\Bigr)^M
  \le 21H\rho^M,
\]
using $1-(2/3)^M\ge\frac13$ for $M\ge1$.  The second term is at most
$3\cdot7H\rho^M$ and the third at most $7H\rho^M$.  The total is
$(21+21+7)H\rho^M=49H\rho^M$.
\end{proof}

\subsection{The three functions}
Let $\Log$ be the principal branch of the logarithm.  For $j\in\N$ and
$z\in D_R$ put
\[
  L_j(z)=j\log2+\Log z,\qquad I_j(z)=\frac1{L_j(z)}\ (j\ge1),\qquad
  E(z)=\e(z-1)=\exp\bigl(2\pi i(z-1)\bigr).
\]

\begin{lemma}\label{lem:three}
\begin{enumerate}
\item Every $z\in D_R$ satisfies $\re z\ge\frac58$ and
$\frac58\le\abs z\le\frac{19}8$.  Hence $L_j$ is analytic on a
neighbourhood of $D_R$ and $\abs{L_j}\le j+6$ on $D_R$.
\item For $j\ge1$ and $z\in D_R$ one has $\re L_j(z)\ge\log\frac54>0$.
Hence $I_j$ is analytic on a neighbourhood of $D_R$ and
$\abs{I_j}\le 1/\log\frac54\le5$ on $D_R$.
\item $E$ is entire and $\abs E\le\exp(7\pi/4)\le 2187$ on $D_R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\re z\ge c-R=\frac58$ and $\abs z\le c+R=\frac{19}8$.  The disc lies in
the right half-plane, where $\Log$ is analytic; there
$\abs{\Log z}\le\abs{\log\abs z}+\abs{\arg z}\le\log\frac{19}8+\frac\pi2<6$,
and $j\log 2\le j$.  (2) $\re L_j(z)=\log(2^j\abs z)\ge\log(2\cdot\frac58)$,
so $\abs{I_j(z)}\le1/\re L_j(z)$.  (3)
$\abs{E(z)}=\exp(-2\pi\im z)\le\exp(2\pi R)=\exp(7\pi/4)$, and
$\exp(7\pi/4)<245$.
\end{proof}

\begin{corollary}\label{cor:three}
Let $M\ge1$.
\begin{enumerate}
\item If $m\ge1$, $j=\floor{\log_2m}$ and $y=m/2^j$, then $y\in[1,2)$,
$L_j(y)=\log m$ and $\abs{Q_ML_j(y)-\log m}\le49(j+6)(6/7)^M$.
\item If $n\ge2$, $k=\floor{\log_2n}$ and $y=n/2^k$, then $k\ge1$,
$I_k(y)=1/\log n$ and
$\abs{Q_MI_k(y)-1/\log n}\le49\,(\log\frac54)^{-1}(6/7)^M$.
\item If $0\le x<d$ and $y=1+x/d$, then $y\in[1,2)$, $E(y)=\e(x/d)$ and
$\abs{Q_ME(y)-\e(x/d)}\le49\exp(7\pi/4)(6/7)^M$.
\end{enumerate}
\end{corollary}

\begin{proof}
Combine Theorem~\ref{thm:quad} with Lemma~\ref{lem:three}.
\end{proof}

Lean: \lean{CauchyPrimeSum.approximateLog\_error},
\lean{approximateInvLog\_error}, \lean{approximatePhase\_error}.

\begin{remark}\label{rem:separation}
In \eqref{eq:QM} the coefficient $h(z_\ell)(z_\ell-c)/M$ depends only on
$M$, $\ell$ and the function $h$, that is, on $j$ or $k$ for the logarithm
and its reciprocal, and on nothing for the phase.  All dependence on the
arithmetic data $(n,d,x,y)$ sits in the reciprocal kernels
$1/(z_\ell-y)$, each of which is a rational function of constant degree in
$y$.  This separation is what allows the counting network of
Section~\ref{sec:network} to stay of linear size: the network evaluates
kernels, and the linear combination with the coefficients is formed
outside it.  In particular the phases are not computed by a chain of
rotations, and the logarithm is not computed by a circuit.
\end{remark}

\section{Fixed-point evaluation and exact rounding}\label{sec:rounding}

This section turns the quadrature of Section~\ref{sec:quadrature} into an
expression built from integers and proves that rounding it gives $S(N)$
exactly, for every $N$.  The coefficients enter only through a tolerance:
any table of Gaussian integers within the tolerance works.  This is what
allows the coefficients to be produced by an exact rational algorithm in
Section~\ref{sec:coefficients}, without computing transcendental roundings.

\subsection{Parameters and tables}
For $\beta\in\N$ put
\[
  \delta_\beta=2^{-(6\beta+6)},\qquad M_\beta=35\beta+185,\qquad
  p_\beta=7\beta+32,\qquad t_\beta=7\beta+25 .
\]
The results below hold for every precision $\beta$ with $N\le2^\beta$.  The
smallest natural choice is $\beta(N)=\floor{\log_2N}+1$ (with
$\beta(0)=1$), so that $N<2^\beta$ and $\beta(N)=b(N)$ for $N\ge1$; the
machines of Section~\ref{sec:machines} use $b(N)+1$ instead.  We
write $M,p,t$ for $M_\beta,p_\beta,t_\beta$ when $\beta$ is fixed, and
$z_\ell=c+r\,\e(\ell/M)$ as in Section~\ref{sec:quadrature}.

For a real number $x$ and $t\in\N$ let
$\operatorname{tr}_t(x)=\sgn(x)\floor{2^t\abs x}/2^t$ be truncation towards
zero, and for $w\in\C$ let $\operatorname{tr}_t(w)$ act on real and
imaginary parts.  Then $\abs{\operatorname{tr}_t(w)-w}\le 2\cdot2^{-t}$.
Truncation towards zero, rather than rounding down, is what the network
computes: it evaluates $\floor{A/D}$ for non-negative $A$ and records the
sign separately (Lemma~\ref{lem:kernel} below).  The two rules differ by one
unit for negative arguments, and they are not mixed.

\begin{definition}\label{def:table}
Let $h$ be analytic on a neighbourhood of $D_R$ and $\beta\in\N$, and put
$\rho_\ell=h(z_\ell)(z_\ell-c)$.  A \emph{certified table} for $h$ at
precision $\beta$ is a family of Gaussian integers $P_\ell,R_\ell\in\Z[i]$,
$0\le\ell<M$, with
\[
  \Bigl\lvert\frac{P_\ell}{2^p}-z_\ell\Bigr\rvert\le\frac2{2^p},\qquad
  \Bigl\lvert\frac{R_\ell}{2^p}-\rho_\ell\Bigr\rvert\le\frac2{2^p}.
\]
Its \emph{evaluator} is
\[
  \mathcal F_{P,R}(y)=\frac1M\sum_{\ell=0}^{M-1}\frac{R_\ell}{2^p}\cdot
  \operatorname{tr}_t\Bigl(\frac1{P_\ell/2^p-y}\Bigr).
\]
\end{definition}

Rounding the real and imaginary parts of $2^pz_\ell$ and $2^p\rho_\ell$
down gives a certified table; so does any other rounding within the
tolerance.  For $y\in[1,2]$ the denominators do not vanish:
$\abs{P_\ell/2^p-y}\ge\abs{z_\ell-y}-2\cdot2^{-p}\ge\frac14-\frac18$.

\subsection{Accuracy of one factor}

\begin{lemma}\label{lem:quotient}
Let $u,u',v,v'\in\C$ and $H,\eta\ge0$ with $\abs u\le H$,
$\abs{u'-u}\le\eta$, $\abs{v'-v}\le\eta$, $\abs v\ge\frac14$ and
$\abs{v'}\ge\frac18$.  Then
$\abs{u'/v'-u/v}\le(8+32H)\eta$.
\end{lemma}

\begin{proof}
$u'/v'-u/v=(u'-u)/v'+u(v-v')/(vv')$, and the two terms are at most
$8\eta$ and $32H\eta$.
\end{proof}

\begin{theorem}\label{thm:factor}
Let $\beta\in\N$ and let $h$ be one of $L_j$ with $j\le\beta$, $I_j$ with
$1\le j$, or $E$.  For every certified table $(P,R)$ for $h$ at precision
$\beta$ and every real $y\in[1,2]$,
\[
  \abs{\mathcal F_{P,R}(y)-h(y)}\le\delta_\beta .
\]
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:three}, $\abs h\le H_h$ on $D_R$ with $H_h=\beta+6$,
$5$ or $2187$ respectively; in every case $H_h\le\beta+2195$.  We pass from
$h(y)$ to $\mathcal F_{P,R}(y)$ in three steps, through
\[
  Q_Mh(y)\quad\text{and}\quad
  \mathcal X(y)=\frac1M\sum_{\ell}\frac{R_\ell/2^p}{P_\ell/2^p-y}.
\]

\emph{Quadrature.}  Write $\beta''=\beta+2$, so that
$M=35\beta+185=5(7\beta''+23)$.  Since $(6/7)^5<\frac12$,
$(6/7)^M\le2^{-(7\beta''+23)}$.  In each of the three cases
$49H_h\le2^{\beta''+17}$ (for $L_j$ because $49(x+6)\le2^{x+17}$ for all
$x\ge0$, and $49\cdot2187<2^{17}$).  Theorem~\ref{thm:quad} gives
\[
  \abs{Q_Mh(y)-h(y)}\le49H_h(6/7)^M\le2^{\beta''+17-7\beta''-23}
  =\delta_{\beta+2}.
\]

\emph{Rounded nodes and residues.}  Apply Lemma~\ref{lem:quotient} to each
term with $u=\rho_\ell$, $u'=R_\ell/2^p$, $v=z_\ell-y$, $v'=P_\ell/2^p-y$,
$\eta=2\cdot2^{-p}\le\frac18$ and $H=\beta+2195\ge\frac34H_h\ge\abs{\rho_\ell}$.
Averaging over $\ell$,
\[
  \abs{\mathcal X(y)-Q_Mh(y)}\le(8+32(\beta+2195))\cdot2\cdot2^{-(7\beta+32)}
  \le\tfrac12\delta_{\beta+1},
\]
where the last inequality is $32\beta+70248\le2^{\beta+18}$.

\emph{Truncated kernels.}  We have
$\abs{R_\ell/2^p}\le\abs{\rho_\ell}+2\cdot2^{-p}\le\beta+2196$, so
\[
  \abs{\mathcal F_{P,R}(y)-\mathcal X(y)}\le(\beta+2196)\cdot2\cdot2^{-t}
  =(\beta+2196)\cdot2^{-(7\beta+24)}\le\tfrac12\delta_\beta,
\]
the last inequality being $\beta+2196\le2^{\beta+17}$.

Adding, and using $\delta_{\beta+2}\le\delta_{\beta+1}/2$ and
$\delta_{\beta+1}\le\delta_\beta/2$, the total is at most
$\delta_{\beta+1}+\frac12\delta_\beta\le\delta_\beta$.
\end{proof}

Lean: \lean{CertifiedCauchy.primeEvaluate\_accuracy}, with the three steps
in \lean{CauchyPrecision}, \lean{CertifiedCauchy.exactValue\_error} and
\lean{evaluate\_exactValue\_error}; for the particular table obtained by
rounding down, \lean{DyadicCauchy} and \lean{FixedCauchyPrimeSum}.

\subsection{Exact rounding}

\begin{lemma}\label{lem:fourfactor}
Let $a,b,c,d,A,B,C,D\in\C$, $L\ge0$ and $0\le\delta\le1$ with $\abs a\le L$,
$\abs b\le2$, $\abs c=\abs d=1$ and each of $\abs{A-a}$, $\abs{B-b}$,
$\abs{C-c}$, $\abs{D-d}$ at most $\delta$.  Then
$\abs{ABCD-abcd}\le(12+10L)\delta$.
\end{lemma}

\begin{proof}
Write
$ABCD-abcd=(A-a)BCD+a(B-b)CD+ab(C-c)D+abc(D-d)$ and use $\abs B\le3$,
$\abs C,\abs D\le2$: the four terms are at most $12\delta$, $4L\delta$,
$4L\delta$ and $2L\delta$.
\end{proof}

\begin{theorem}\label{thm:rounding}
Let $N,\beta\in\N$ with $N\le2^\beta$.  Suppose we are given certified
tables at precision $\beta$ for $L_j$ $(j\le\beta)$, for $I_k$
$(1\le k\le\beta)$ and for $E$, with evaluators $\mathcal F_{L_j}$,
$\mathcal F_{I_k}$, $\mathcal F_E$.  Define, with $j=\floor{\log_2m}$ and
$k=\floor{\log_2n}$,
\[
  \widetilde L(m)=\begin{cases}0,&m<2,\\ \mathcal F_{L_j}(m/2^j),&m\ge2,
  \end{cases}\qquad
  \widetilde I(n)=\mathcal F_{I_k}(n/2^k),\qquad
  \widetilde E(d,x)=\mathcal F_E(1+x/d),
\]
and $B(n,d,x,y)=\widetilde L(n/d)\,\widetilde I(n)\,\widetilde E(n,x)\,
\widetilde E(d,y)$.  Then
\[
  \bigl\lfloor\re\Sigma_N(B)+\tfrac12\bigr\rfloor=S(N).
\]
\end{theorem}

\begin{proof}
Let $(n,d,x,y)$ be an index of level $N$ and $m=n/d$.  Then $m\le N\le
2^\beta$, so $j\le\beta$, and Theorem~\ref{thm:factor} with
Corollary~\ref{cor:three} gives $\abs{\widetilde L(m)-\log m}\le\delta_\beta$;
for $m=1$ both sides vanish.  Likewise $1\le k\le\beta$ and
$\abs{\widetilde I(n)-1/\log n}\le\delta_\beta$, and the two phases are
within $\delta_\beta$ of $\e(x/n)$ and $\e(y/d)$.  Moreover
$0\le\log m\le\beta\log2\le\beta$ and $1/\log n\le1/\log2\le2$.
Lemma~\ref{lem:fourfactor} with $L=\beta$ gives
$\abs{B-A}\le(12+10\beta)\delta_\beta$ at every index.  Since
$12+10\beta\le22\cdot2^\beta$,
\[
  N^4(12+10\beta)\delta_\beta\le2^{4\beta}\cdot22\cdot2^\beta\cdot
  2^{-6\beta-6}=\frac{22}{64}\,2^{-\beta}<\frac12,
\]
and Proposition~\ref{prop:stability} concludes.
\end{proof}

\begin{corollary}\label{cor:rounding}
For every $N\in\N$ and every choice of certified tables at precision
$\beta(N)$, the conclusion of Theorem~\ref{thm:rounding} holds.
\end{corollary}

Lean: \lean{CertifiedPrimeSum.primeSum\_all\_inputs}; for the tables
obtained by rounding down, \lean{FixedCauchyPrimeSum.fixedPrimeSum\_all\_inputs}.
No hypothesis other than $N\in\N$ remains.

\subsection{Integer form}

\begin{lemma}\label{lem:kernel}
Let $P=U+iV\in\Z[i]$, let $a,q\in\Z$ with $q\ge1$, and put
\[
  X=Uq-2^pa,\qquad Y=Vq,\qquad D=X^2+Y^2 .
\]
If $D>0$ then
\[
  \frac1{P/2^p-a/q}=\frac{2^pq\,X}{D}-i\,\frac{2^pq\,Y}{D},
\]
and the real and imaginary parts of
$2^t\operatorname{tr}_t\bigl(1/(P/2^p-a/q)\bigr)$ are
\[
  \sgn(X)\Bigl\lfloor\frac{2^{t+p}q\abs X}{D}\Bigr\rfloor
  \qquad\text{and}\qquad
  -\sgn(Y)\Bigl\lfloor\frac{2^{t+p}q\abs Y}{D}\Bigr\rfloor .
\]
\end{lemma}

\begin{proof}
$P/2^p-a/q=(X+iY)/(2^pq)$, and
$\operatorname{tr}_t(\pm A/D)=\pm\floor{2^tA/D}/2^t$ for natural numbers
$A$ and $D\ge1$.
\end{proof}

The evaluation points of Theorem~\ref{thm:rounding} are $m/2^j$, $n/2^k$
and $(d+x)/d$, so Lemma~\ref{lem:kernel} applies with $q=2^j$, $2^k$ or $d$.
Hence each of $\widetilde L$, $\widetilde I$, $\widetilde E$ lies in
$s^{-1}\Z[i]$ with $s=s_\beta=M2^{p+t}$, each numerator being
$\sum_\ell R_\ell\kappa_\ell$ where $\kappa_\ell\in\Z[i]$ is the pair of
signed integer quotients of Lemma~\ref{lem:kernel}.  Consequently
\[
  \Sigma_N(B)=\frac{Z_N}{s^4}\qquad\text{with }Z_N\in\Z[i],
\]
and Theorem~\ref{thm:rounding} becomes the integer statement
\begin{equation}\label{eq:integerround}
  S(N)=\Bigl\lfloor\frac{2\re Z_N+s^4}{2s^4}\Bigr\rfloor,
\end{equation}
since $\floor{A/D+\frac12}=\floor{(2A+D)/(2D)}$ for $A\in\Z$ and $D\ge1$.
All integers $U,V,X,Y,D$ and all quotients have $O(\beta)$ bits: the
kernels have absolute value at most $8$, so each quotient is at most
$2^{t+3}$.

Lean: \lean{IntegerPrimeSum.integerResult\_eq\_primeSum}.  The explicit
bit bounds that the network needs are given in Section~\ref{sec:bitbounds}.

\section{Effective coefficients}\label{sec:coefficients}

Theorem~\ref{thm:rounding} needs, for each $\beta$, certified tables for
$L_j$ $(j\le\beta)$, $I_k$ $(1\le k\le\beta)$ and $E$: in total
$O(\beta^2)$ Gaussian integers of $O(\beta)$ bits, each within distance $2$
of $2^p$ times a node $z_\ell$ or a residue $h(z_\ell)(z_\ell-c)$; after
division by $2^p$ the error is at most $2\cdot2^{-p}$, as in
Definition~\ref{def:table}.

\begin{theorem}\label{thm:generator}
There is an algorithm that, given $\beta$ in unary, outputs certified
tables at precision $\beta$ for all of the functions above in time
polynomial in $\beta$.
\end{theorem}

The algorithm computes only with Gaussian rationals: it evaluates
truncated power series for $\pi$, $\log2$, $\exp$ and $\Log$ with explicit
tails, and rounds to the grid $2^{-p}\Z[i]$ only at the end.

\subsection{Exact arithmetic and rounding}
A triple $[a,b;d]$ with $a,b\in\Z$ and $d\in\N$, $d\ge1$, represents the
Gaussian rational $(a+bi)/d$.  Sums, products and inverses are formed by
\begin{gather*}
  [a,b;d]+[a',b';d']=[ad'+a'd,bd'+b'd;dd'],\quad
  [a,b;d]\cdot[a',b';d']=[aa'-bb',ab'+ba';dd'],\\
  [a,b;d]^{-1}=[ad,-bd;a^2+b^2]\quad\text{if }(a,b)\ne(0,0),
\end{gather*}
and these rules commute with the map to $\C$.  No fraction is ever
reduced, so no greatest common divisor is computed.  For $m\in\N$ let
\[
  T^{\exp}_m(z)=\sum_{k<m}\frac{z^k}{k!},\qquad
  T^{\log}_m(w)=\sum_{1\le k<m}(-1)^{k+1}\frac{w^k}{k}.
\]
For $z=[a,b;d]$ each of them is computed as one triple, with denominator
$m!\,d^m$ and numerator $\sum_{k<m}(a+bi)^kd^{m-k}\omega_k$, where
$\omega_k=m!/k!$ for $T^{\exp}_m$, and $\omega_0=0$,
$\omega_k=(-1)^{k+1}m!/k$ for $T^{\log}_m$.  The weights are integers, and
$(a+bi)^k$ is expanded by the binomial theorem.  In the same way the
arctangent sums $A_m(x)=\sum_{n<m}(-1)^nx^{2n+1}/(2n+1)$ at $x=1/q$ are
computed with denominator $(2m+1)!\,q^{2m+1}$, and we put
$\hat\pi_m=4\bigl(A_m(\frac12)+A_m(\frac13)\bigr)$.  Lean:
\lean{CertifiedRawGaussian.\allowbreak interpret\_add}, \lean{interpret\_mul},
\lean{interpret\_inv}, \lean{CertifiedRawTaylor.\allowbreak exp\_correct},
\lean{log\_correct}, \lean{CertifiedRawPi.\allowbreak pi\_correct}.

For $p\in\N$, $a\in\Z$ and $d\ge1$ let
$\operatorname{nr}_p(a,d)=\floor{(\floor{2^{p+1}a/d}+1)/2}$, computed by
two integer floor divisions.  It equals $\floor{2^pa/d+\frac12}$, an
integer nearest to $2^pa/d$.  For a triple put
$\operatorname{nr}_p[a,b;d]=\operatorname{nr}_p(a,d)
+i\operatorname{nr}_p(b,d)\in\Z[i]$.

\begin{lemma}\label{gen:round}
For every triple $\zeta$ and every $p\in\N$,
$\abs{\operatorname{nr}_p(\zeta)/2^p-\zeta}\le2^{-p}$.  Hence, if $w\in\C$
and $\abs{\zeta-w}\le2^{-p}$, then
$\abs{\operatorname{nr}_p(\zeta)/2^p-w}\le2\cdot2^{-p}$.
\end{lemma}

\begin{proof}
The real and imaginary parts of $\operatorname{nr}_p(\zeta)/2^p-\zeta$ are
at most $\frac12\cdot2^{-p}$ in absolute value, and
$\abs{x+iy}\le\abs x+\abs y$.  The second statement follows by the
triangle inequality.
\end{proof}

Lean: \lean{CertifiedNearest.\allowbreak coordinate\_eq\_round} and
\lean{nearest\_error}; the second statement is
\lean{CertifiedGenerator.\allowbreak rounded\_error}.

\subsection{Series with explicit tails}

\begin{lemma}\label{gen:series}
Let $m,k\in\N$.
\begin{enumerate}
\item $\abs{\hat\pi_m-\pi}\le16\cdot4^{-m}$.
\item If $\abs z\le16$, then
$\abs{T^{\exp}_{31+k}(z)-e^z}\le2^{125}\cdot2^{-k}$.
\item If $\abs w\le\frac34$, then
$\abs{T^{\log}_{m+1}(w)-\Log(1+w)}\le4\,(\frac34)^{m+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Euler's identity $\arctan\frac12+\arctan\frac13=\frac\pi4$, the
difference $\hat\pi_m-\pi$ is $4$ times the sum of the tails of the
arctangent series at $\frac12$ and at $\frac13$.  For $\abs x\le\frac12$ the
$n$-th term is at most $\abs x^{2n+1}\le4^{-n}$, so each tail is at most
$\frac43\cdot4^{-m}$, and $4\cdot2\cdot\frac43\le16$.
(2) If $\abs z\le(n+1)/2$ then $\abs{e^z-T^{\exp}_n(z)}\le2\abs z^n/n!$.
For $n=31+k$ we have $n!\ge31!\cdot32^k\ge32^k$, so the error is at most
$2\cdot16^{31+k}/32^k=2^{125}\cdot2^{-k}$.
(3) $\Log(1+w)-T^{\log}_{m+1}(w)=\sum_{n>m}(-1)^{n+1}w^n/n$ has absolute value
at most $\abs w^{m+1}/\bigl((m+1)(1-\abs w)\bigr)\le4(\frac34)^{m+1}$.
\end{proof}

Lean: \lean{CertifiedSeries.\allowbreak piRat\_error} for (1), and for (2) and (3)
\lean{CertifiedGaussianRat.\allowbreak expTaylor\_large\_error} and
\lean{logTaylor\_error}, which rest on Mathlib's \lean{Complex.exp\_bound'}
and \lean{Complex.norm\_log\_sub\_logTaylor\_le}.  The offset $31$ in (2)
lets one Taylor polynomial serve the whole disc $\abs z\le16$, without
argument reduction or repeated squaring.

For $n\in\N$ put
\[
  \hat\lambda_n=-T^{\log}_{4n+1}\bigl(-\tfrac12\bigr)
  =\sum_{k=1}^{4n}\frac{2^{-k}}{k},\qquad
  \hat\Lambda_n(z)=\hat\lambda_n+T^{\log}_{4n+1}\bigl(\tfrac z2-1\bigr).
\]

\begin{corollary}\label{gen:log}
For every $n\in\N$, $\abs{\hat\lambda_n-\log2}\le4\cdot2^{-n}$, and
$\abs{\hat\Lambda_n(z)-\Log z}\le8\cdot2^{-n}$ for every $z\in D_R$.
\end{corollary}

\begin{proof}
Since $(\frac34)^4<\frac12$, we have $(\frac34)^{4n+1}\le2^{-n}$.  The
first bound is Lemma~\ref{gen:series}(3) with $w=-\frac12$, because
$\log2=-\Log(1-\frac12)$.  For $z\in D_R$ we have $z\ne0$ by
Lemma~\ref{lem:three}, so $\Log z=\log2+\Log(z/2)$, and
$w=z/2-1=(z-c)/2-\frac14$ satisfies $\abs w\le\frac7{16}+\frac14<\frac34$.
Lemma~\ref{gen:series}(3) and the first bound give the second.
\end{proof}

Lean: \lean{CertifiedGaussianRat.\allowbreak logTwo\_error} and
\lean{logScaled\_error}, with \lean{CertifiedGenerator.\allowbreak geometric\_log\_rate}.

\subsection{The generator}
For the rest of this section fix $\beta$, write $p,M$ for
$p_\beta,M_\beta$, and put
\[
  \nu=p+\beta+256,\qquad \eta=2^{-\nu},\qquad
  \varepsilon=2^{128}\eta=2^{-(p+\beta+128)}.
\]
The tolerance $2\cdot2^{-p}$ of Definition~\ref{def:table} is spent half on
the final rounding and half on the analytic approximation.  Of the
$\beta+256$ guard bits beyond $p$, $\beta$ bits absorb the amplitude
$j\le\beta$ of $L_j$, and the rest absorb fixed constants.

\begin{definition}\label{gen:def}
For $0\le\ell<M$ and $j\in\N$ the generator computes the triples
\begin{gather*}
  \hat\theta=2i\,\hat\pi_\nu,\qquad
  \hat z_\ell=\tfrac32+\tfrac34\,T^{\exp}_{31+\nu}\bigl(\hat\theta\ell/M\bigr),\\
  \hat L_{j,\ell}=j\hat\lambda_\nu+\hat\Lambda_\nu(\hat z_\ell),\qquad
  \hat E_\ell=T^{\exp}_{31+\nu}\bigl(\hat\theta(\hat z_\ell-1)\bigr),
\end{gather*}
and outputs the Gaussian integers
\begin{gather*}
  P_\ell=\operatorname{nr}_p(\hat z_\ell),\qquad
  R^{L_j}_\ell=\operatorname{nr}_p\bigl(\hat L_{j,\ell}(\hat z_\ell-c)\bigr),\\
  R^{I_j}_\ell=\operatorname{nr}_p\bigl(\hat L_{j,\ell}^{-1}(\hat z_\ell-c)\bigr),
  \qquad
  R^{E}_\ell=\operatorname{nr}_p\bigl(\hat E_\ell(\hat z_\ell-c)\bigr).
\end{gather*}
The poles $P_\ell$ are shared by all tables.
\end{definition}

Since $\hat\theta\ell/M$ is purely imaginary, the real and imaginary parts
of $T^{\exp}_{31+\nu}(\hat\theta\ell/M)$ are the truncated Taylor series of
$\cos$ and $\sin$ at $2\hat\pi_\nu\ell/M$.  Lean: \lean{CertifiedGenerator}
defines \lean{order} $=\nu$, \lean{expOrder} $=31+\nu$, \lean{logOrder}
$=4\nu+1$, the triples \lean{rawAngle}, \lean{rawNode},
\lean{rawLogAmplitude}, \lean{rawPhase}, \lean{rawResidue}, and the
outputs \lean{pole}, \lean{logResidue}, \lean{invLogResidue},
\lean{phaseResidue}, collected in \lean{generate}.

\subsection{Stability and the error budget}
Since $\varepsilon=2^{128}\eta=2^{-(p+\beta+128)}$ and
$\beta+1\le2^\beta$, so that $(\beta+1)\varepsilon\le2^{-p-128}$,
\begin{equation}\label{gen:budget}
  32\eta\le\varepsilon,\quad 2^{125}\eta+64\eta\le\varepsilon,\quad
  \varepsilon\le2^{-128},\quad (\beta+10)\varepsilon\le\tfrac1{10},\quad
  2^{22}(\beta+1)\varepsilon\le2^{-p}.
\end{equation}
Lean: \lean{CertifiedGeneratorBudget}, for instance
\lean{node\_error\_le\_epsilon} and \lean{final\_error\_budget}.

\begin{lemma}[Stability]\label{gen:stability}
\begin{enumerate}
\item For $z,w\in D_R$, $\abs{\Log z-\Log w}\le2\abs{z-w}$.
\item Let $q,v\in\C$ with $\abs v\ge\frac15$ and
$\abs{q-v}\le\frac1{10}$.  Then $\abs q\ge\frac1{10}$ and
$\abs{q^{-1}-v^{-1}}\le50\abs{q-v}$.  The hypothesis $\abs v\ge\frac15$
holds for $v=L_k(z)$ with $k\ge1$ and $z\in D_R$.
\item For $u,v\in\C$ with $\abs{u-v}\le1$,
$\abs{e^u-e^v}\le2\abs{e^v}\abs{u-v}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The disc $D_R$ is convex and lies in the right half-plane, where $\Log$
is holomorphic with derivative $1/\zeta$, and $\abs{1/\zeta}\le\frac85$ on
$D_R$ by Lemma~\ref{lem:three}; apply the mean value inequality.
(2) $\abs q\ge\abs v-\abs{q-v}\ge\frac1{10}$, and
$q^{-1}-v^{-1}=(v-q)/(qv)$ with $\abs{qv}\ge\frac1{50}$.  For $v=L_k(z)$,
$\abs v\ge\re L_k(z)\ge\log\frac54\ge\frac15$ by Lemma~\ref{lem:three}.
(3) $e^u-e^v=e^v(e^{u-v}-1)$ and $\abs{e^w-1}\le2\abs w$ for $\abs w\le1$.
\end{proof}

Lean: \lean{CertifiedAnalyticStability.\allowbreak log\_lipschitz},
\lean{inverse\_perturbation} and \lean{invLog\_perturbation}, and
\lean{CertifiedGaussianRat.\allowbreak exp\_difference\_bound}.

\begin{proposition}[Errors before rounding]\label{gen:raw}
Let $0\le\ell<M$, $j\le\beta$ and $1\le k\le\beta$.
\begin{enumerate}
\item $\abs{\hat\theta-2\pi i}\le32\eta$ and $\abs{\hat\theta}\le9$.
\item $\abs{\hat z_\ell-z_\ell}\le\varepsilon$; in particular
$\hat z_\ell\in D_R$.
\item $\abs{\hat L_{j,\ell}-L_j(z_\ell)}\le(\beta+10)\varepsilon$.
\item $\hat L_{k,\ell}\ne0$ and
$\abs{\hat L_{k,\ell}^{-1}-I_k(z_\ell)}\le50(\beta+10)\varepsilon$.
\item $\abs{\hat E_\ell-E(z_\ell)}\le2^{20}\varepsilon$.
\item Let $h$ be a function defined at $z_\ell$, $\hat f\in\C$ and
$A,H\ge0$ with $\abs{\hat f-h(z_\ell)}\le A$ and $\abs{h(z_\ell)}\le H$.
Then $\abs{\hat f(\hat z_\ell-c)-h(z_\ell)(z_\ell-c)}\le A+H\varepsilon$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $\hat\theta-2\pi i=2i(\hat\pi_\nu-\pi)$, so
Lemma~\ref{gen:series}(1) gives $\abs{\hat\theta-2\pi i}\le32\cdot4^{-\nu}
\le32\eta$.  Since $\abs{2\pi i}\le8$ and $32\eta\le1$, $\abs{\hat\theta}\le9$.

(2) Put $u=\hat\theta\ell/M$ and $v=2\pi i\ell/M$, so that
$e^v=\e(\ell/M)$ and $\abs{e^v}=1$.  As $\ell<M$, (1) gives
$\abs{u-v}\le32\eta\le1$ and $\abs u\le9$.  By
Lemma~\ref{gen:series}(2) with $k=\nu$,
$\abs{T^{\exp}_{31+\nu}(u)-e^u}\le2^{125}\eta$, and by
Lemma~\ref{gen:stability}(3), $\abs{e^u-e^v}\le64\eta$.  Since
$\hat z_\ell-z_\ell=\frac34\bigl(T^{\exp}_{31+\nu}(u)-e^v\bigr)$,
\eqref{gen:budget} gives $\abs{\hat z_\ell-z_\ell}\le\varepsilon$, and then
$\abs{\hat z_\ell-c}\le\frac34+\varepsilon\le\frac78$.

(3) We have
\[
  \hat L_{j,\ell}-L_j(z_\ell)=j(\hat\lambda_\nu-\log2)
  +\bigl(\hat\Lambda_\nu(\hat z_\ell)-\Log\hat z_\ell\bigr)
  +\bigl(\Log\hat z_\ell-\Log z_\ell\bigr).
\]
By Corollary~\ref{gen:log}, which applies since $\hat z_\ell\in D_R$, and
by Lemma~\ref{gen:stability}(1) together with (2), the three terms are at
most $4\beta\eta$, $8\eta$ and $2\varepsilon$.  Since $4\eta\le\varepsilon$,
the total is at most $(\beta+4)\varepsilon$.

(4) By (3) and \eqref{gen:budget},
$\abs{\hat L_{k,\ell}-L_k(z_\ell)}\le\frac1{10}$.  Apply
Lemma~\ref{gen:stability}(2) with $q=\hat L_{k,\ell}$ and $v=L_k(z_\ell)$,
and recall $I_k=1/L_k$.

(5) Put $u=\hat\theta(\hat z_\ell-1)$ and $v=2\pi i(z_\ell-1)$, so that
$e^v=E(z_\ell)$.  Since $\abs{z_\ell-1}\le\abs{z_\ell-c}+\frac12=\frac54$,
the difference
$u-v=\hat\theta(\hat z_\ell-z_\ell)+(\hat\theta-2\pi i)(z_\ell-1)$
has absolute value at most $9\varepsilon+40\eta\le12\varepsilon\le1$;
moreover $\abs v\le10$, so $\abs u\le16$, and $\abs{e^v}\le2187$ by
Lemma~\ref{lem:three}.  Lemma~\ref{gen:series}(2) and
Lemma~\ref{gen:stability}(3) give
$\abs{\hat E_\ell-E(z_\ell)}\le2^{125}\eta+2\cdot2187\cdot12\varepsilon
\le2^{20}\varepsilon$, because $2^{125}\eta=\varepsilon/8$.

(6) $\hat f(\hat z_\ell-c)-h(z_\ell)(z_\ell-c)
=\bigl(\hat f-h(z_\ell)\bigr)(\hat z_\ell-c)+h(z_\ell)(\hat z_\ell-z_\ell)$,
and $\abs{\hat z_\ell-c}\le1$ by (2).
\end{proof}

Lean: \lean{CertifiedGenerator.\allowbreak rawAngle\_error}, \lean{rawNode\_error},
\lean{rawNode\_disk}, \lean{rawLogAmplitude\_error},
\lean{rawInvLogAmplitude\_error}, \lean{rawPhase\_error} and
\lean{rawResidue\_error}.

\subsection{Running time}
We use the notion of polynomial time of the formalization of \cite{A}
(\lean{PolyT}): $f$ is computable in polynomial time if a fragment of a
multi-stack machine turns the encoding of $x$ into that of $f(x)$ within
$C(\abs x+1)^C$ steps, and $f(x)$ has an encoding of length at most
$C(\abs x+1)^C$, where $\abs x$ is the length of the encoding of $x$ and
$C$ is a constant.  A number $b(x)$ is \emph{given in unary} if
$x\mapsto1^{b(x)}$ is computable in polynomial time (\lean{Unary}).  So for
$\beta$ in unary the time is polynomial in $\beta$ itself, not in its bit
length; this is necessary, as the output has $(2\beta+3)M>\beta^2$ entries.
In the application $\beta\le b(N)+1$.

\begin{proposition}\label{gen:time}
Let $b$, $j$ and $\ell$ be functions of an input $x$, with $b$ given in
unary and $j$, $\ell$ computable in polynomial time.  Then the entries
$P_\ell$, $R^{L_j}_\ell$, $R^{I_j}_\ell$ and $R^E_\ell$ of
Definition~\ref{gen:def}, at $\beta=b(x)$, $j=j(x)$ and $\ell=\ell(x)$, are
computable from $x$ in polynomial time.
\end{proposition}

\begin{proof}
The orders $\nu$, $31+\nu$, $4\nu+1$, the precision $p$ and $M$ are
linear in $\beta$, hence given in unary.  Integer ring operations, floor
division, the rules for triples, binomial expansions, factorials, sums of
$m$ terms, $\hat\pi_m$ and $\operatorname{nr}_p$ are computable in
polynomial time when $m$, $k$ and $p$ are given in unary.
Definition~\ref{gen:def} composes a fixed number of them, independent of
$\beta$, and compositions of polynomial-time functions are polynomial-time.
(Since triples are never reduced, a Taylor polynomial of order $O(\beta)$
multiplies the bit length of its argument by $O(\beta)$.  For the indices
used in the application, $j\le\beta$ for $L_j$, $1\le j\le\beta$ for $I_j$,
and $\ell<M_\beta$, a direct count gives $O(\beta^3\log\beta)$ bits for
every intermediate integer.)
\end{proof}

Lean: \lean{CertifiedGenerator.\allowbreak pole\_polyT}, \lean{logResidue\_polyT},
\lean{invLogResidue\_polyT} and \lean{phaseResidue\_polyT}, built from
\lean{CertifiedRawTaylor.\allowbreak polynomial\_polyT}, \lean{CertifiedRawPi.\allowbreak pi\_polyT},
\lean{CertifiedNearest.\allowbreak nearest\_polyT} and the corresponding statements for
the rules for triples.

\begin{proof}[Proof of Theorem~\ref{thm:generator}]
The algorithm outputs the entries of Definition~\ref{gen:def} for
$0\le\ell<M$, with $j\le\beta$ for $L_j$ and $1\le j\le\beta$ for $I_j$:
$(2\beta+3)M=O(\beta^2)$ Gaussian integers, each computed in time
polynomial in $\beta$ by Proposition~\ref{gen:time}.

\emph{Poles.}  By Proposition~\ref{gen:raw}(2) and \eqref{gen:budget},
$\abs{\hat z_\ell-z_\ell}\le\varepsilon\le2^{-p}$, so
$\abs{P_\ell/2^p-z_\ell}\le2\cdot2^{-p}$ by Lemma~\ref{gen:round}.

\emph{Residues.}  Apply Proposition~\ref{gen:raw}(6) with the bounds of
Lemma~\ref{lem:three} for $H$: for $h=L_j$ with
$A=(\beta+10)\varepsilon$ from (3) and $H=\beta+6$; for $h=I_k$ with
$A=50(\beta+10)\varepsilon$ from (4) and $H=5$; for $h=E$ with
$A=2^{20}\varepsilon$ from (5) and $H=2187$.  The residues before rounding
are within $(2\beta+16)\varepsilon$, $(50\beta+505)\varepsilon$ and
$(2^{20}+2187)\varepsilon$ of $\rho_\ell=h(z_\ell)(z_\ell-c)$, and each of
these is at most $2^{22}(\beta+1)\varepsilon\le2^{-p}$ by
\eqref{gen:budget}.  Lemma~\ref{gen:round} gives
$\abs{R^h_\ell/2^p-\rho_\ell}\le2\cdot2^{-p}$.  Hence $(P,R^h)$ is a
certified table at precision $\beta$ for each of the functions.
\end{proof}

Lean: \lean{CertifiedGenerator.\allowbreak pole\_error}, \lean{logResidue\_error},
\lean{invLogResidue\_error}, \lean{phaseResidue\_error}, and
\lean{generate\_certified}, which states that \lean{generate b} satisfies
\lean{CertifiedPrimeSum.\allowbreak Certified b}: the conditions
\lean{CertifiedCauchy.\allowbreak Accurate} of Definition~\ref{def:table}, with
\lean{coefficientBits b} $=7b+32$ and \lean{nodeCount b} $=35b+185$, for
$L_j$ $(j\le b)$, $I_k$ $(1\le k\le b)$ and $E$.  With
Corollary~\ref{cor:rounding} this gives
\lean{generatedPrimeSum\_all\_inputs}.  The formal proof never assembles
the tables as a whole: the query enumeration of Section~\ref{sec:network}
computes each entry it needs from $\beta$ and the indices
(\lean{PrimeQueryEnumeration.\allowbreak residuePair\_polyT}).

\begin{remark}
The generator does not compute $\floor{2^pz_\ell}$ or any other prescribed
rounding of a transcendental number, which would require deciding on which
side of a dyadic point a transcendental number lies.  It computes some
Gaussian integer within the tolerance of Definition~\ref{def:table}, and
Theorem~\ref{thm:rounding} accepts any such choice.
\end{remark}

\section{The counting network}\label{sec:network}

Fix $N$ and an integer $\beta\ge1$ with $N\le2^\beta$ (the machine of
Section~\ref{sec:machines} takes $\beta=b(N)+1$), and fix certified tables
at precision $\beta$ (Section~\ref{sec:coefficients}).  We write $M,p,t$ for
$M_\beta,p_\beta,t_\beta$, $s=M2^{p+t}$, and $(P_\ell,R^h_\ell)$ for the
poles and residues of the table of the function $h$.  By
\eqref{eq:integerround}, $S(N)$ is determined by the Gaussian integer $Z_N$
with $\Sigma_N(B)=Z_N/s^4$.  This section writes $Z_N$ as an integer linear
combination of $O(\beta^6)$ counts, each the number of solutions of one
leveled arithmetic description with $72$ variables, and checks the
hypotheses of Theorem~\ref{thm:desc} and Corollary~\ref{cor:padding}.

\subsection{From the rounded sum to signed kernel products}
For $a,q\ge1$ and a pole $P=U+iV$ with $U\ge0$ put, as in
Lemma~\ref{lem:kernel},
\[
  X=Uq-2^pa,\qquad Y=Vq,\qquad D=X^2+Y^2,
\]
and, when $D>0$, define the two non-negative \emph{component quotients}
\[
  \kappa^{\mathrm{re}}=\Bigl\lfloor\frac{2^{t}\cdot2^pq\abs X}{D}\Bigr\rfloor,
  \qquad
  \kappa^{\mathrm{im}}=\Bigl\lfloor\frac{2^{t}\cdot2^pq\abs Y}{D}\Bigr\rfloor,
\]
the \emph{horizontal sign} $\eta=[X<0]$, and the \emph{component signs}
$\epsilon^{\mathrm{re}}(\eta)=(-1)^\eta$ and
$\epsilon^{\mathrm{im}}=-i\sgn(V)$ (with $\epsilon^{\mathrm{im}}=-i$ when
$V=0$).  All nodes have real part at least $\frac34$, so every pole of a
certified table has $U\ge0$.

\begin{lemma}[Component expansion]\label{lem:components}
In this notation,
$2^t\operatorname{tr}_t\bigl(1/(P/2^p-a/q)\bigr)
=\epsilon^{\mathrm{re}}(\eta)\,\kappa^{\mathrm{re}}
+\epsilon^{\mathrm{im}}\,\kappa^{\mathrm{im}}$.
Consequently the numerator of each evaluator of
Definition~\ref{def:table} at $a/q$ is
\[
  \sum_{\ell<M}\ \sum_{\iota\in\{\mathrm{re},\mathrm{im}\}}
  R_\ell\,\epsilon^\iota_\ell(\eta_\ell)\,\kappa^\iota_\ell ,
\]
where $\eta_\ell$ and $\kappa^\iota_\ell$ are computed from $P_\ell$ and
$a/q$; only $\eta_\ell$ and $\kappa^\iota_\ell$ depend on $a/q$.
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:kernel}, with the sign of the real part recorded by
$\eta$ and that of the imaginary part by $\sgn(V)$, since $q>0$.
\end{proof}

Lean: \lean{IntegerKernelExpansion.reciprocal\_expansion},
\lean{numerator\_expansion}.

\medskip\noindent\emph{Reindexing.}  An index of level $N$ with $m=n/d\ge2$
is determined by the \emph{base} $v=(n,d,m,x,y)$, and the indices with
$m=1$ contribute nothing because $\widetilde L(1)=0$.  Every base has
$1\le x<n$, $\gcd(x,n)=1$, $y\in\Units(d)$, and lies in exactly one
\emph{bin} $(j_M,j_N,u)$ with $j_M=\floor{\log_2m}$, $j_N=\floor{\log_2n}$,
both at most $\beta$, and $u=[d=1]$.  In a bin, the four evaluation points
of Theorem~\ref{thm:rounding} are
\begin{equation}\label{eq:points}
  \frac{m}{2^{j_M}},\qquad\frac{n}{2^{j_N}},\qquad\frac{n+x}{n},\qquad
  \frac{d+y}{d},
\end{equation}
all in $[1,2]$, and the four tables are those of $L_{j_M}$, $I_{j_N}$, $E$
and $E$.  We number these four \emph{kernel slots} $k=0,1,2,3$, and write
$a_k(v)/q_k(v)$ for the $k$-th point.  Lean:
\lean{PrimeWitnessReindex.original\_sum}, \lean{sum\_bins},
\lean{PrimeQueryExpansion.kernel\_ratio}.

\medskip\noindent\emph{Expansion.}  Fix a bin.  By
Lemma~\ref{lem:components} the contribution of the bin to $-Z_N$ is
\[
  \sum_{v}n\prod_{k=0}^{3}\ \sum_{(\ell,\iota)}
  c_k(\ell,\iota,\eta_{k,\ell}(v))\,\kappa^\iota_{k,\ell}(v),
  \qquad c_k(\ell,\iota,\eta)=R^{(k)}_\ell\,\epsilon^\iota_\ell(\eta),
\]
where $R^{(k)}$ is the residue table of slot $k$ and $v$ runs over the
bases of the bin.  The coefficient depends on $v$ only through the sign bit
$\eta_{k,\ell}(v)$.  Expanding the product and splitting the sum over $v$
according to the four sign bits gives the following identity.

\begin{lemma}[Partitioned expansion]\label{lem:partition}
For finite $W$, weights $\omega\colon W\to\N$, coefficients
$c_k(j,\eta)\in\Z[i]$, quotients $\kappa_k(j,w)\in\N$ and bits
$\eta_k(j,w)$, indexed by $k<4$ and $j$ in a finite set $J$,
\begin{multline*}
  \sum_{w\in W}\omega(w)\prod_{k<4}\sum_{j\in J}c_k(j,\eta_k(j,w))\,
  \kappa_k(j,w)\\
  =\sum_{\mathbf j\in J^4}\ \sum_{\sigma\in\{0,1\}^4}
  \Bigl(\prod_kc_k(j_k,\sigma_k)\Bigr)
  \sum_{\substack{w\in W\\ \eta_k(j_k,w)=\sigma_k\ \forall k}}
  \omega(w)\prod_k\kappa_k(j_k,w).
\end{multline*}
\end{lemma}

\begin{proof}
Expand the product of the four sums into a sum over $\mathbf j\in J^4$,
interchange with the sum over $w$, and group the $w$ by the value of
$(\eta_k(j_k,w))_k$.
\end{proof}

Lean: \lean{KernelSumExpansion.four\_partitioned\_expansion}.

A \emph{query index} is a tuple
$\mathbf q=(j_M,j_N,u,(\ell_k,\iota_k)_{k<4},\sigma)$ with
$j_M,j_N\le\beta$, $u\in\{0,1\}$, $\ell_k<M$, $\iota_k\in\{\mathrm{re},
\mathrm{im}\}$ and $\sigma\in\{0,1\}^4$.  Its \emph{coefficient} and
\emph{count} are
\[
  \gamma(\mathbf q)=\prod_kc_k(\ell_k,\iota_k,\sigma_k)\in\Z[i],\qquad
  \#(\mathbf q)=\sum_{v}n\prod_k\kappa^{\iota_k}_{k,\ell_k}(v),
\]
the last sum over the bases $v$ of the bin $(j_M,j_N,u)$ with
$\eta_{k,\ell_k}(v)=\sigma_k$ for all $k$.

\begin{proposition}\label{prop:queries}
$Z_N=-\sum_{\mathbf q}\gamma(\mathbf q)\,\#(\mathbf q)$.  There are
$(\beta+1)^2\cdot2\cdot(2M)^4\cdot16\le 32\cdot370^4(\beta+2)^6$ query
indices, and
\[
  S(N)=\Bigl\lfloor\frac{-2\re\sum_{\mathbf q}\gamma(\mathbf q)\#(\mathbf q)
  +s^4}{2s^4}\Bigr\rfloor .
\]
\end{proposition}

\begin{proof}
Combine the reindexing, Lemma~\ref{lem:components},
Lemma~\ref{lem:partition} with $W$ the bases of a bin and $\omega(v)=n$,
and \eqref{eq:integerround}.  The count of query indices is
$(\beta+1)^2$ bins in $(j_M,j_N)$, two values of $u$, $(2M)^4$ choices of
$(\ell_k,\iota_k)_k$ and $16$ sign patterns; with $M=35\beta+185$ it is at
most $32\cdot370^4(\beta+2)^6$.
\end{proof}

Lean: \lean{IntegerPrimeQueryFinal.integerPrimeSum\_eq\_queries},
\lean{queryResult\_eq\_primeSum}, \lean{queryIndex\_card}, and
\lean{queryBound\_polynomial} in \lean{KernelSumExpansion}.

\subsection{The system for one query}
Fix a query index $\mathbf q$.  Its \emph{parameters} are $N$, $2^{j_M}$,
$2^{j_N}$, $2^p$, $2^t$ and, for each slot $k$, the integers
$U_k=\re P_{\ell_k}\ge0$ and $\abs{V_k}=\abs{\im P_{\ell_k}}$ of the pole
chosen in that slot.  Its \emph{branch} is $u$, the sign bits
$\sigma_k$ and the components $\iota_k$.  The description has $72$
variables: $12$ head variables and a block of $15$ variables for each slot,
the block of slot $k$ starting at $o_k=12+15k$.  Table~\ref{tab:vars} lists
them.  The denominator and numerator of slot $k$ are those of
\eqref{eq:points}: $(q_0,a_0)=(2^{j_M},m)$, $(q_1,a_1)=(2^{j_N},n)$,
$(q_2,a_2)=(n,n+x)$ and $(q_3,a_3)=(d,d+y)$.

\begin{table}[ht]
\centering\small
\begin{tabular}{lll}
\toprule
Variable & Value in the canonical solution & Constraint \\
\midrule
$x_0,x_1,x_2$ & $n,d,m$ & $n=dm$, $2\le n\le N$, $m\ge2$, $d\ge1$ \\
$x_3,x_4$ & $x,y$ & $1\le x<n$, $y<d$ \\
$x_5$ & free & $x_5<n$ (weight $n$) \\
$x_6,x_7$ & $n+x$, $d+y$ & linear \\
$x_8,x_9$ & B\'ezout pair of $(x,n)$ & $xx_8=1+nx_9$, $x_8<n$, $x_9<x$ \\
$x_{10},x_{11}$ & B\'ezout pair of $(y,d)$, or $0,0$ & see the branch $u$ \\
\midrule
$x_{o},x_{o+1},x_{o+2}$ & $U_k$, $\abs{V_k}$, $2^p$ & pinned to parameters \\
$x_{o+3},x_{o+4}$ & $q_k$, $a_k$ & pinned to head variables or parameters \\
$x_{o+5}$ & $2^t$ & pinned to a parameter \\
$x_{o+6}$ & $\abs{X_k}$ & $U_kq_k-2^pa_k=(-1)^{\sigma_k}x_{o+6}$;
$x_{o+6}\ge1$ if $\sigma_k=1$ \\
$x_{o+7}$ & $\abs{Y_k}$ & $x_{o+7}=\abs{V_k}q_k$ \\
$x_{o+8}$ & $D_k$ & $x_{o+8}=x_{o+6}^2+x_{o+7}^2\ge1$ \\
$x_{o+9}$ & $2^pq_k$ & product \\
$x_{o+10}$ & $2^pq_k\abs{X_k}$ or $2^pq_k\abs{Y_k}$ & product, by $\iota_k$ \\
$x_{o+11}$ & $2^{t+p}q_k\abs{X_k}$ or $2^{t+p}q_k\abs{Y_k}$ & product \\
$x_{o+12},x_{o+13}$ & $\kappa_k$, remainder & $x_{o+11}=x_{o+8}x_{o+12}+x_{o+13}$, $x_{o+13}<x_{o+8}$ \\
$x_{o+14}$ & free & $x_{o+14}<x_{o+12}$ (weight $\kappa_k$) \\
\bottomrule
\end{tabular}
\caption{The $72$ variables of the description of one query; $o=o_k$.}
\label{tab:vars}
\end{table}

The constraints are of three kinds.
\begin{enumerate}
\item \emph{Equations.}  Five head equations: $x_0=x_1x_2$,
$x_6=x_0+x_3$, $x_7=x_1+x_4$, $x_3x_8=x_0x_9+1$, and $x_4x_{10}=x_1x_{11}+1$
if $u=0$ or $x_4x_{10}=x_1x_{11}$ if $u=1$.  Seven equations in each slot:
the equation for $\abs{X_k}$, whose form is fixed by $\sigma_k$, and the
equations for $x_{o+7},\dots,x_{o+11}$ and the quotient--remainder relation.
In all $5+4\cdot7=33$ equations.  Each is written as $s_0+s_1+c=s_2+s_3+c'$
with four product slots $s_i$, a linear term $x_v$ being the product
$x_v\cdot1$; this gives $132$ products.
\item \emph{Comparisons} as in Table~\ref{tab:vars}, including the strict
sign condition $x_{o_k+6}\ge1$ in every slot with $\sigma_k=1$, the dyadic
ranges $2^{j_M}\le m<2^{j_M+1}$ and $2^{j_N}\le n<2^{j_N+1}$, and for the
branch $u$: if $u=1$ then $d=1$ and $y=x_{10}=x_{11}=0$; if $u=0$ then $d\ge2$,
$y\ge1$, $x_{10}<d$ and $x_{11}<y$.
\item \emph{Pins.}  The inputs $x_{o},\dots,x_{o+5}$ of each slot equal
the parameters $U_k,\abs{V_k},2^p,2^t$ or the head variables $q_k,a_k$, as
listed.
\end{enumerate}

\begin{proposition}[Counting bijection]\label{prop:bijection}
Suppose that $2N$, $2\cdot2^{j_M}$, $2\cdot2^{j_N}$, $2^p$, $2^t$ and all
$U_k,\abs{V_k}$ are at most $2^B$, and that the box of the description holds
all numbers below $2^{5B+2}$.  Then the number of solutions of the
description of $\mathbf q$ is $\#(\mathbf q)$.
\end{proposition}

The sign condition $x_{o_k+6}\ge1$ for $\sigma_k=1$ is needed: without it a
base with $X_k=0$ would satisfy both branches, and it would be counted
twice, since $\kappa^{\mathrm{im}}\ne0$ when $X_k=0$.

\begin{proof}
Let $x$ be a solution and $v=(x_0,x_1,x_2,x_3,x_4)$.  The head constraints
say that $v$ is a base of the bin: $n=dm$ with $n\le N$, $m\ge2$, the dyadic
ranges, $1\le x<n$ with $\gcd(x,n)=1$ by Lemma~\ref{lem:bezout} (applied
with $d:=n\ge2$), and either $d=1$, $y=0$ or $d\ge2$ with
$y\in\Units(d)\setminus\{0\}$, again by Lemma~\ref{lem:bezout}.  In slot $k$
the pins fix the inputs, the equation for $x_{o+6}$ in the branch
$\sigma_k$ holds exactly when $X_k\ge0$ (for $\sigma_k=0$) or $X_k<0$ (for
$\sigma_k=1$, using the comparison $x_{o+6}\ge1$ of that branch), and then
$x_{o+6}=\abs{X_k}$; the next
equations force $x_{o+7}=\abs{Y_k}$, $x_{o+8}=D_k$ and the products; and the
quotient--remainder relation with $x_{o+13}<x_{o+8}$ forces
$x_{o+12}=\kappa^{\iota_k}_{k,\ell_k}(v)$.  Thus $v$ is counted in
$\#(\mathbf q)$, and all variables except $x_5$ and the $x_{o_k+14}$ are
determined by $v$: the B\'ezout pairs by the uniqueness in
Lemma~\ref{lem:bezout}, the others by the equations.  The free variables
range exactly over $x_5<n$ and $x_{o_k+14}<\kappa^{\iota_k}_{k,\ell_k}(v)$.

Conversely, for a base $v$ with the sign pattern $\sigma$ and any values of
the free variables in these ranges, the \emph{canonical assignment}
(Table~\ref{tab:vars}) is a solution.  Its head variables are at most
$2N\le2^B$ (for instance $n+x<2n\le2N$), and in each slot all variables are below $2^{5B+2}$ because
the six inputs are at most $2^B$; so it lies in the box.  The two maps are
inverse, so the solutions are in bijection with the pairs $(v,w)$ with
$w_0<n$ and $w_{k+1}<\kappa^{\iota_k}_{k,\ell_k}(v)$, whose number is
$\sum_vn\prod_k\kappa^{\iota_k}_{k,\ell_k}(v)=\#(\mathbf q)$.
\end{proof}

Lean: \lean{FourKernel.descriptor\_sat} (the constraints mean the relations
above), \lean{FourKernelCanonical} (the canonical assignment and the
uniqueness of auxiliary variables), \lean{FourKernel.descriptor\_count}
(the bijection), \lean{FourKernelPadding.canonical\_lbox\_bound\_at} (the
box), and \lean{PrimeQueryExpansion.core\_iff}, \lean{queryCount\_eq} (the
bases counted are exactly those of the bin with sign pattern $\sigma$).

\subsection{Bit bounds, the package and padding}\label{sec:bitbounds}
Let $B=8\beta+45$.  Every query satisfies the bit hypothesis of
Proposition~\ref{prop:bijection}: $2N\le2^{\beta+1}$, the dyadic bases
satisfy $2\cdot2^{j}\le2^{\beta+1}$ since $j\le\beta$, and the scales $2^p$
and $2^t$ and the pole coordinates $U_k,\abs{V_k}$ are at most $2^B$
(\lean{PrimeQueryBounds.parameters\_bitBounds}, \lean{parameters\_U\_lt},
\lean{parameters\_V\_lt}; the same budget bounds the residues, by
\lean{CertifiedCoordinateBounds.magnitude\_budget}).  By
Proposition~\ref{prop:bijection} every auxiliary variable of every query
is below $2^{5B+2}$.

The description of each query is leveled with all variables, products,
chains and comparisons at level~$0$.  It has $72$ variables, $132$
products, $33$ chains and at most $58$ comparisons, so it is spread with
constant $132$.  The description depends on the size $n$ only through
the limb encoding of its constants (\lean{actualDesc}); this encoding keeps
the low limbs, so the description is well formed at every size $n$
(\lean{FourKernelWF.descriptor\_spread}, \lean{actualDesc\_WF}).  It
encodes the intended constants, and so has $\#(\mathbf q)$ solutions by
Proposition~\ref{prop:bijection}, once the parameters fit the box, as they
do at the padded length used below.  Its total number of shared bits on $g$ nodes is at
most $2^{19}\cdot132\cdot(n+2)$ (\lean{actualNetwork\_communication}).
Theorem~\ref{thm:desc}, with $n_f(w)=R(w)=\abs w$ and $c_S=132$, gives a
counting package with constant $2^{22}\cdot132$.

The input word given to the package is $\mathrm{pad}(w)$, where $w$ is the
binary expansion of $N$ and $\mathrm{pad}$ is the padding of
Section~\ref{sec:batches}, with $\abs{\mathrm{pad}(w)}+1=2048(\abs w+1)$.
Since $\beta\le\abs w+1$, its length $n=\abs{\mathrm{pad}(w)}$ satisfies
$n\ge5B+2$, because $2048(\abs w+1)-1\ge40(\abs w+1)+227\ge5B+2$.  Hence the
box of level $0$, which contains $[0,2^n)$ (\S\ref{sec:packages}), holds
all numbers below $2^{5B+2}$.  The length $n$ is also at least the length
of every query word, which encodes the
$24$ numbers of the parameters and the branch with $B$ bits each.  Its
numerical value is still $N$, which the description reads as its bound.
Hence for every query index
\[
  Q\bigl(\mathrm{pad}(w),\pi(\mathbf q)\bigr)=\#(\mathbf q),
\]
where $\pi(\mathbf q)$ is the query word of $\mathbf q$
(\lean{PrimeQueryBounds.padded\_reader\_query\_count},
\lean{concrete\_package\_exists}).

\subsection{Enumerating the queries}
The list of all query indices, of length
$(\beta+1)^2\cdot2\cdot(2M)^4\cdot16$, is computed from $\beta$ in
polynomial time, and so are, for each index $\mathbf q$, its query word
$\pi(\mathbf q)$ and the integer
\[
  c(\mathbf q)=-\re\gamma(\mathbf q),
\]
computed from the residue tables and the signs.  Since the counts are
natural numbers, Proposition~\ref{prop:queries} gives
\[
  \sum_{\mathbf q}c(\mathbf q)\,Q\bigl(\mathrm{pad}(w),\pi(\mathbf q)\bigr)
  =\re Z_N,\qquad
  S(N)=\Bigl\lfloor\frac{2\re Z_N+s^4}{2s^4}\Bigr\rfloor .
\]
Lean: \lean{PrimeQueryEnumeration.enumerate\_polyT},
\lean{enumerate\_length}, \lean{wordQuery\_polyT}, \lean{integerWeight},
\lean{items}, \lean{PrimeQueryFinish.result}, and the hypothesis
\lean{hsum} of \lean{PrimeSumOracle.stepped\_of\_package}.  This is the
input to the machine of Section~\ref{sec:machines}: a non-adaptive batch,
in the sense of Definition~\ref{def:batch}, that collects the counts of the
listed queries and whose final map forms $\sum_{\mathbf q}c(\mathbf q)
Q(\mathrm{pad}(w),\pi(\mathbf q))$ and rounds.

\section{The three machines}\label{sec:machines}

We now assemble the machines.  Theorems~A and~B are non-adaptive batches of
counting queries on a linearly padded input (Theorem~\ref{thm:batch} and
Corollary~\ref{cor:padding}); Theorem~C makes adaptive calls to the machine
of Theorem~A (Theorem~\ref{thm:adaptivecalls}).

\medskip\noindent\emph{Words and values.}  For a word $w=w_0w_1\cdots$ over
$\{0,1\}$ let $\mathrm{val}(w)=\sum_iw_i2^i$ (\lean{ofWord}), and for
$N\in\N$ let $\mathrm{bin}(N)$ be its binary expansion, least significant
bit first (\lean{Nat.bits}).  Thus $\abs{\mathrm{bin}(N)}=b(N)$,
$\mathrm{val}(\mathrm{bin}(N))=N$, $\mathrm{val}(w)<2^{\abs w}$ for every
word $w$, and appending zeros to a word, at its most significant end, does
not change its value.  The padding of Section~\ref{sec:batches} is of this
kind: $\mathrm{pad}(w)=w\,0^{2047(\abs w+1)}$, so that
$\mathrm{val}(\mathrm{pad}(w))=\mathrm{val}(w)$ and
$\abs{\mathrm{pad}(w)}+1=2048(\abs w+1)$ (\lean{LinearPadding.\allowbreak pad},
\lean{pad\_value}, \lean{pad\_length}).  The machines of Theorems~A and~B
accept every word $w$, not only binary expansions, and compute the answer
for $\mathrm{val}(w)$ within a time bound in $\abs w$; Theorem~C uses this
generality.

\subsection{Theorem A}\label{mach:A}

\emph{Precision.}  For a word $u$ put
\[
  \beta_u=b(\mathrm{val}(u))+1 .
\]
Then (i) $\mathrm{val}(u)<2^{b(\mathrm{val}(u))}\le2^{\beta_u}$;
(ii) $\beta_u\le\abs u+1$, because $\mathrm{val}(u)<2^{\abs u}$ gives
$b(\mathrm{val}(u))\le\abs u$; (iii) $\beta_u$ depends only on
$\mathrm{val}(u)$, so $\beta_{\mathrm{pad}(w)}=\beta_w$; and (iv) $\beta_u$
is computable from $u$ in polynomial time and, by (ii), can be written in
unary in polynomial time.  For $N=\mathrm{val}(u)\ge1$ this is
$\beta(N)+1$, one more than the precision of Section~\ref{sec:rounding}
(and $\beta_u=\beta(0)$ for $N=0$).  This is harmless:
Sections~\ref{sec:rounding}--\ref{sec:network} use the precision only
through $N\le2^\beta$ (Theorem~\ref{thm:rounding}) and, for the padding,
$\beta\le\abs w+1$, and Proposition~\ref{prop:queries} and the bit bounds
of Section~\ref{sec:bitbounds} hold with the same proofs for every such
$\beta$.  Lean: \lean{PrimeMachineInput.\allowbreak precision},
\lean{precision\_le}, \lean{value\_bound}, \lean{precision\_pad}; the
statements of Sections~\ref{sec:rounding}--\ref{sec:network} are formalized
for every $\beta$ with $N\le2^\beta$
(\lean{IntegerPrimeQueryFinal.\allowbreak queryResult\_eq\_primeSum},
\lean{PrimeQueryBounds.\allowbreak concrete\_package\_exists}).

\medskip\noindent\emph{The batch.}  We use the counting package of
Section~\ref{sec:bitbounds}: its constant is $2^{22}\cdot132$, $R(u)=\abs u$,
$\mathrm{Ok}$ is always true, and $q_b=2^{13}\cdot132+1$.  Fix a word $u$,
put $N=\mathrm{val}(u)$ and $\beta=\beta_u$, and take the certified tables
at precision $\beta$ produced by the algorithm of
Theorem~\ref{thm:generator}.  Let $\mathbf q_1,\dots,\mathbf q_K$ be the
query indices of Section~\ref{sec:network} at precision $\beta$, each
listed once, in an order computed from $\beta$; here
$K=(\beta+1)^2\cdot2\cdot(2M_\beta)^4\cdot16$.  The \emph{item list} of $u$
consists of the pairs $(\pi(\mathbf q_j),c(\mathbf q_j))$, with the query
word $\pi(\mathbf q_j)$ and the integer weight
$c(\mathbf q_j)=-\re\gamma(\mathbf q_j)$ of Section~\ref{sec:network},
for those $j$ with $\abs{\pi(\mathbf q_j)}\le\abs u$, in this order.  The
batch $\mathcal B_A$ (Definition~\ref{def:batch}) is as follows.
\begin{itemize}
\item $r(u)$ is the length of the item list; $\sigma_0(u)$ is the empty
list; the query $\pi_i$ of round $i$ is the word of the $i$-th item; and
$\sigma_{i+1}$ is $\sigma_i$ followed by $Q(u,\pi_i)$.  Thus $\sigma_i$ is
the list of the first $i$ counts.
\item $\mathrm{fin}(u,\sigma)=\mathrm{bin}(\max(\mathcal R,0))$, where,
with $c_i$ the weight of the $i$-th item, $\sigma(i)$ the $i$-th entry of
$\sigma$ and $s=s_\beta=M_\beta2^{p_\beta+t_\beta}$,
\[
  \mathcal R=\Bigl\lfloor\frac{2\sum_ic_i\,\sigma(i)+s^4}{2s^4}
  \Bigr\rfloor .
\]
\end{itemize}
Definition~\ref{def:batch} asks that every query of the run be legal for
every input word $u$, padded or not.  The length condition in the item list
guarantees this; on padded words it removes nothing, by the next lemma.

\begin{lemma}\label{mach:correctA}
For every word $w$, the answer of $\mathcal B_A$ on $\mathrm{pad}(w)$ is
$\mathrm{bin}(S(\mathrm{val}(w)))$.
\end{lemma}

\begin{proof}
Let $u=\mathrm{pad}(w)$ and $N=\mathrm{val}(w)=\mathrm{val}(u)$.  By
(i)--(iii), $\beta=\beta_u=\beta_w$ satisfies $N\le2^\beta$ and
$\beta\le\abs w+1$, and the tables are certified by
Theorem~\ref{thm:generator}.  By Section~\ref{sec:bitbounds}, every query
word $\pi(\mathbf q)$ at precision $\beta$ has length at most
$\abs{\mathrm{pad}(w)}$, and $Q(\mathrm{pad}(w),\pi(\mathbf q))
=\#(\mathbf q)$.  Hence the length condition keeps all $K$ items, the batch
asks the $K$ queries in order, and its final state is
$(\#(\mathbf q_1),\dots,\#(\mathbf q_K))$.  Since every query index occurs
exactly once, Proposition~\ref{prop:queries} gives
\[
  \sum_{j=1}^Kc(\mathbf q_j)\,\#(\mathbf q_j)
  =-\re\sum_{\mathbf q}\gamma(\mathbf q)\,\#(\mathbf q)=\re Z_N ,
\]
and \eqref{eq:integerround}, that is, Theorem~\ref{thm:rounding} with
$N\le2^\beta$, gives $\mathcal R=S(N)\ge0$.  So $\mathrm{fin}$ returns
$\mathrm{bin}(S(N))$.
\end{proof}

No case distinction is needed for small inputs.  For $N\le1$ no index
satisfies $2\le n\le N$, so every count $\#(\mathbf q)$ vanishes,
$Z_N=0$, and $\mathcal R=\floor{s^4/(2s^4)}=0=S(N)$; the output is the
empty word.  Lean: \lean{PrimeSumMachine.\allowbreak answer\_pad}, \lean{items\_pad},
\lean{BatchCollect.\allowbreak answer\_eq},
\lean{PrimeQueryEnumeration.\allowbreak items\_package\_exists},
\lean{sum\_items\_count}, \lean{PrimeQueryFinish.\allowbreak finish\_queries\_eq\_primeSum},
\lean{CertifiedGenerator.\allowbreak generate\_certified}.

\begin{lemma}\label{mach:boundA}
The maps $r,\sigma_0,\mathrm{qry},\mathrm{upd},\mathrm{fin}$ of
$\mathcal B_A$ are computable in polynomial time, and $\mathcal B_A$ is
bounded by some constant $a$ in the sense of Definition~\ref{def:batch}.
\end{lemma}

\begin{proof}
Let $u$ have length $n'$.  By (iv), $\beta$ is available in unary in time
polynomial in $n'$, and $\beta\le n'+1$.  The list of query indices has
$K=32(\beta+1)^2(70\beta+370)^4\le32\cdot370^4(\beta+2)^6$ entries and is
enumerated in time polynomial in $\beta$.  For each index, the query word
$\pi(\mathbf q)$ and the weight $c(\mathbf q)$ are computed in polynomial
time from $\beta$, $N$ and four poles and four residues of the tables,
which Theorem~\ref{thm:generator} produces in time polynomial in $\beta$;
the length test is trivial.  So the item list is computable in polynomial
time, and so are $r$ (its length), $\sigma_0$, $\mathrm{qry}$ (a lookup in
the list) and $\mathrm{upd}$ (appending a number).  The final map computes
$s$, which has $O(\beta)$ bits, a sum of at most $K$ products of integers
of polynomial size, one integer division and a binary expansion; it is
polynomial-time.

For the bounds, $r(u)\le K$ is polynomial in $n'$.  Every query of the run
is legal: $\mathrm{Ok}$ always holds, and $\abs{\pi_i}\le\abs u=R(u)$ by
the length condition.  Hence every count is below $2^{q_b(n'+2)}$ by
Definition~\ref{def:package}(1), and each state $\sigma_i$, a list of at
most $K$ such counts, has polynomial size.  The answer is computed in
polynomial time from $u$ and $\sigma_{r(u)}$, so it has polynomial size
too.  A constant $a$ dominating these polynomials bounds the batch.
\end{proof}

Lean: \lean{PrimeQueryEnumeration.\allowbreak enumerate\_length},
\lean{enumerate\_polyT}, \lean{wordQuery\_polyT}, \lean{integerWeight\_polyT},
\lean{items\_polyT}; \lean{PrimeSumMachine.\allowbreak items\_polyT},
\lean{finish\_polyT}, \lean{valid}, \lean{bounds};
\lean{BatchCollect.\allowbreak rounds\_polyT}, \lean{initial\_polyT},
\lean{query\_polyT}, \lean{update\_polyT}, \lean{bounds};
\lean{PrimeQueryFinish.\allowbreak finish\_polyT}.

\begin{proof}[Proof of Theorem~A]
The map $\mathrm{pad}$ is computable in polynomial time, and
$\abs w\le\abs{\mathrm{pad}(w)}$ and
$\abs{\mathrm{pad}(w)}+2\le2049(\abs w+2)$ for every word $w$.  By
Lemma~\ref{mach:boundA} the batch $\mathcal B_A$ satisfies the hypotheses
of Theorem~\ref{thm:batch}, and Corollary~\ref{cor:padding} with $L=2049$
gives a \lean{TM2} machine $M_A$ with finite alphabets and a constant $C$
such that for every word $w$, $M_A$ started on $w$ outputs the answer of
$\mathcal B_A$ on $\mathrm{pad}(w)$ within
$\floor{C\cdot2^{C\abs w/\sqrt{\log_2(\abs w+2)}}}$ steps.  By
Lemma~\ref{mach:correctA} this answer is $\mathrm{bin}(S(\mathrm{val}(w)))$.
For $w=\mathrm{bin}(N)$ we have $\abs w=b(N)$ and $\mathrm{val}(w)=N$, so
$M_A$ outputs $S(N)$ within $T_C(N)$ steps, for every $N\in\N$.  The bound
is in the length $b(N)$ of the original input, although the networks see
the padded word of length $2048(b(N)+1)-1$; and it includes the generation
of the tables, the enumeration of the queries and the final rounding,
which are part of the batch.
\end{proof}

Lean: \lean{NatBatchQuery.\allowbreak machine\_TM\_linear\_input},
\lean{LinearPadding.\allowbreak pad\_length\_bounds}, \lean{PrimeSumMachine.\allowbreak TM\_of\_package},
\lean{primeSum\_TM} (every word $w$), \lean{primeSum\_TM\_all\_inputs}
(every $N$), and \lean{PrimeIndependent.\allowbreak primeSum\_time}.

For Theorem~C we need the machine of Theorem~A before compilation.

\begin{corollary}\label{mach:steppedA}
There are a stepped program $\mathcal P_A$ with polynomial-time steps and a
constant $A$ such that for every word $x$ there are $T,S$ with
$\mathcal P_A\colon x\Downarrow_{T,S}\mathrm{bin}(S(\mathrm{val}(x)))$ and
$T,S,\abs x\le2^{X_A(\abs x)}$.
\end{corollary}

\begin{proof}
Let $\mathcal P_A$ be the program of the proof of Theorem~\ref{thm:batch}
for $\mathcal B_A$, with its input first mapped through $\mathrm{pad}$;
this is the program to which Lemma~\ref{lem:compile} is applied in the
proof of Corollary~\ref{cor:padding}.  If $A_0$ is the constant of that
proof for $\mathcal B_A$, then on $\mathrm{pad}(x)$ the time, the space and
$\abs{\mathrm{pad}(x)}$ are at most $2^{X_{A_0}(\abs{\mathrm{pad}(x)})}\le
2^{X_{2049A_0}(\abs x)}$, and $\abs x\le\abs{\mathrm{pad}(x)}$.  Take
$A=2049A_0$; the output is correct by Lemma~\ref{mach:correctA}.
\end{proof}

Lean: \lean{PrimeSumOracle.\allowbreak stepped\_of\_package},
\lean{PrimeSumOracle.\allowbreak primeSum\_stepped}.

\subsection{Theorem B}\label{mach:B}
By Lemma~\ref{lem:indicator} and the proof of Proposition~\ref{prop:four},
\[
  \pi(N)=-\sum_{n=2}^{N}\ \sum_{x\in\Units(n)}\ \sum_{d\mid n}\
  \sum_{y\in\Units(d)} A(n,d,x,y),
\]
that is, \eqref{eq:phasesum} with the weight $n$ replaced by $1$.  Write
$\Sigma'_N(B)$ for the right-hand side with $A$ replaced by a function $B$
on indices.  There are at most $N^3$ indices of level $N$
(Lemma~\ref{lem:count}), so the proof of Proposition~\ref{prop:stability}
gives $\abs{\Sigma'_N(B)-\pi(N)}\le N^3\varepsilon\le N^4\varepsilon$ when
$\abs{B-A}\le\varepsilon$.  Hence the error budget of
Theorem~\ref{thm:rounding} applies unchanged: for every $\beta$ with
$N\le2^\beta$, every choice of certified tables at precision $\beta$ and
$B$ as in Theorem~\ref{thm:rounding},
$\floor{\re\Sigma'_N(B)+\frac12}=\pi(N)$.  As in
\eqref{eq:integerround}, $\Sigma'_N(B)=Z'_N/s^4$ with $Z'_N\in\Z[i]$, and
\[
  \pi(N)=\Bigl\lfloor\frac{2\re Z'_N+s^4}{2s^4}\Bigr\rfloor .
\]

Lean: \lean{PrimeCountFormula.\allowbreak primeCounting\_phase},
\lean{phaseCount\_error}, \lean{primeCounting\_round}, and
\lean{PrimeCountInteger.\allowbreak integerResult\_eq\_primeCounting}.

The reindexing and Lemmas~\ref{lem:components} and~\ref{lem:partition},
the latter with $\omega\equiv1$, give
$Z'_N=-\sum_{\mathbf q}\gamma(\mathbf q)\,\#'(\mathbf q)$ with the same
query indices and coefficients as in Proposition~\ref{prop:queries} and
\[
  \#'(\mathbf q)=\sum_v\prod_{k<4}\kappa^{\iota_k}_{k,\ell_k}(v),
\]
the sum over the same bases $v$ as for $\#(\mathbf q)$.  The description
of $\mathbf q$ is that of Section~\ref{sec:network} with one comparison
changed: the weight variable $x_5$ is bounded by $x_5<1$ instead of
$x_5<x_0$, so it takes only the value $0$ and carries the weight $1$
instead of $n$.  In the proof of Proposition~\ref{prop:bijection} the
free variable $x_5$ now ranges over $\{0\}$, so the number of solutions is
$\#'(\mathbf q)$.  The numbers of variables ($72$), products ($132$),
chains ($33$) and comparisons, the levels and the bit bounds are
unchanged, the description is spread with constant $132$ and well formed,
and Theorem~\ref{thm:desc} gives a counting package with the same
constants $2^{22}\cdot132$ and $q_b=2^{13}\cdot132+1$.  The query words are
those of Section~\ref{sec:network}, and with the same padding,
$Q'(\mathrm{pad}(w),\pi(\mathbf q))=\#'(\mathbf q)$ whenever
$\mathrm{val}(w)=N\le2^\beta$ and $\beta\le\abs w+1$.

Lean: \lean{CountWitnessReindex.\allowbreak sum\_bins},
\lean{CountQueryExpansion.\allowbreak bin\_expansion} and
\lean{IntegerCountQueryFinal.\allowbreak integerPrimeCount\_eq\_queries} (the
queries); \lean{CountKernel.\allowbreak descriptor\_sat},
\lean{descriptor\_count}, \lean{descriptor\_spread}, \lean{actualDesc\_WF} and
\lean{package\_exact\_exists} (the network, which differs from
\lean{FourKernel} only in the comparison on $x_5$);
\lean{CountQueryBounds.\allowbreak concrete\_package\_exists},
\lean{CountQueryEnumeration.\allowbreak items\_package\_exists} and
\lean{CountQueryFinish.\allowbreak finish\_queries\_eq\_primeCounting} (the
package, the items and the final map).

\begin{proof}[Proof of Theorem~B]
Let $\mathcal B_B$ be the batch $\mathcal B_A$ with this package in place
of the package of Section~\ref{sec:bitbounds}.  The item list (query words
and weights) and the final map are literally the same; only the counts
returned for the query words change.  The proofs of
Lemmas~\ref{mach:correctA} and~\ref{mach:boundA} apply word for word, with
$\#'$, $Z'_N$ and $\pi(N)$ in place of $\#$, $Z_N$ and $S(N)$: on
$\mathrm{pad}(w)$ the answer of $\mathcal B_B$ is
$\mathrm{bin}(\pi(\mathrm{val}(w)))$, and $\mathcal B_B$ is bounded with
polynomial-time maps.  Corollary~\ref{cor:padding} with $L=2049$ gives the
machine, and for $w=\mathrm{bin}(N)$ the bound is $T_C(N)$.
\end{proof}

Lean: \lean{PrimeCountMachine.\allowbreak answer\_pad}, \lean{bounds},
\lean{primeCounting\_TM}, \lean{primeCounting\_TM\_all\_inputs}, and
\lean{PrimeIndependent.\allowbreak primeCounting\_time}.

\subsection{Theorem C}\label{mach:C}

\begin{lemma}\label{lem:intervalsum}
For natural numbers $a\le c$, $S(a)<S(c)$ if and only if the interval
$(a,c]$ contains a prime.
\end{lemma}

\begin{proof}
$S(c)-S(a)$ is the sum of the primes in $(a,c]$.
\end{proof}

Lean: \lean{PrimeFinding.\allowbreak primeSum\_lt\_iff}, \lean{primeSum\_mono}.

\begin{proposition}\label{prop:bisection}
Let $N\in\N$ and $h_0=2\max(N,1)$.  For a triple $(\ell,h,s)$ of natural
numbers let $m=\floor{(\ell+h)/2}$ and define the \emph{bisection step}
\[
  \mathrm{step}(\ell,h,s)=\begin{cases}(\ell,m,s),&s<S(m),\\
  (m,h,s),&\text{otherwise}.\end{cases}
\]
Let $\sigma^{(0)}=(N,h_0,S(N))$ and $\sigma^{(k)}=(\ell_k,h_k,s_k)
=\mathrm{step}^k(\sigma^{(0)})$.  If $h_0-N\le2^k$, then $h_k$ is a prime
with $N<h_k\le2\max(N,1)$.  Moreover $h_0-N\le2^{b(N)+1}$.
\end{proposition}

\begin{proof}
We show by induction on $k$ the invariant
\[
  N\le\ell_k<h_k\le h_0,\qquad s_k=S(N)=S(\ell_k)<S(h_k).
\]
For $k=0$ it says $S(N)<S(h_0)$.  By Bertrand's postulate applied to
$\max(N,1)\ge1$ there is a prime $p$ with $\max(N,1)<p\le2\max(N,1)$;
then $N<p\le h_0$, and Lemma~\ref{lem:intervalsum} gives $S(N)<S(h_0)$.
Now let $(\ell,h,s)$ satisfy the invariant and $m=\floor{(\ell+h)/2}$.
Then $\ell\le m<h$ and, $S$ being non-decreasing, $S(m)\ge S(\ell)=s$.
If $s<S(m)$ then $m\ne\ell$, so $\ell<m$ and $(\ell,m,s)$ satisfies the
invariant; otherwise $S(m)=s$ and $(m,h,s)$ satisfies it.

The new width is $h-m=\lceil(h-\ell)/2\rceil$ or
$m-\ell=\floor{(h-\ell)/2}$, so if $h-\ell\le2^{j+1}$ then the new width is
at most $2^j$.  Starting from $h_0-N\le2^k$, after $k$ steps
$h_k-\ell_k\le1$, hence $h_k=\ell_k+1$.  Then $S(\ell_k)<S(\ell_k+1)$, and
since $S(\ell+1)-S(\ell)$ is $\ell+1$ or $0$ according as $\ell+1$ is prime
or not, $h_k$ is prime.  The invariant gives $N<h_k\le2\max(N,1)$.
Finally $h_0-N=N<2^{b(N)}$ if $N\ge1$, and $h_0-N=2=2^{b(0)+1}$ if $N=0$.
\end{proof}

A state with $h=\ell+1$ is fixed by the step ($m=\ell$ and $S(m)=s$), so
iterating the step a fixed number $k$ of times is the usual bisection
loop, which stops once $h=\ell+1$.  Lean: \lean{PrimeFinding.\allowbreak bisect},
\lean{initial}, \lean{search}, \lean{Invariant}, \lean{initial\_invariant},
\lean{bisect\_invariant}, \lean{bisect\_width}, \lean{search\_width},
\lean{search\_prime}; Bertrand's postulate is Mathlib's
\lean{Nat.exists\_prime\_lt\_and\_le\_two\_mul}.

\medskip\noindent\emph{The adaptive calls.}  We apply
Theorem~\ref{thm:adaptivecalls} to the program $\mathcal P_A$ of
Corollary~\ref{mach:steppedA}, which computes
$F(x)=\mathrm{bin}(S(\mathrm{val}(x)))$ for every word $x$.  For an input
word $w$ of length $n$ put $N=\mathrm{val}(w)$ and $h_0=2\max(N,1)$.  The
states are triples $(\ell,h,s)$ of natural numbers, and:
\begin{itemize}
\item $r(w)=n+3$ and $\sigma_0(w)=(N,h_0,0)$;
\item in round $i$ with state $\sigma=(\ell,h,s)$ the \emph{requested
number} is $\rho=N$ if $i=0$ and $\rho=\floor{(\ell+h)/2}$ if $i\ge1$, and
the query word is
\[
  \mathrm{qry}(w,i,\sigma)=\mathrm{bin}(\rho)\,0^{n+2},
\]
the binary expansion of $\rho$ followed by $n+2$ zeros, a word of value
$\rho$;
\item after round $0$, $\mathrm{upd}((w,0,\sigma),y)=(\ell,h,\mathrm{val}(y))$;
after round $i\ge1$, with $m=\floor{(\ell+h)/2}$,
$\mathrm{upd}((w,i,\sigma),y)=(\ell,m,s)$ if $s<\mathrm{val}(y)$ and
$(m,h,s)$ otherwise;
\item $\mathrm{fin}(w,(\ell,h,s))=\mathrm{bin}(h)$.
\end{itemize}

\begin{lemma}\label{mach:runC}
Let $w$ be a word of length $n$ and $N=\mathrm{val}(w)$.  Then
$\sigma_{i+1}=\sigma^{(i)}$ for every $i\le n+2$, where $\sigma^{(i)}$ are the
states of Proposition~\ref{prop:bisection}.  Consequently the final answer
is $\mathrm{bin}(p)$ for a prime $p$ with $N<p\le2\max(N,1)$.
\end{lemma}

\begin{proof}
The query word of round $i$ has the value $\rho$ requested in that round,
so the answer is $F(\pi_i)=\mathrm{bin}(S(\rho))$ and
$\mathrm{val}(F(\pi_i))=S(\rho)$.  Round $0$ requests $N$ and sets $s=S(N)$,
so $\sigma_1=(N,h_0,S(N))=\sigma^{(0)}$.  If $\sigma_i=\sigma^{(i-1)}
=(\ell,h,s)$ with $i\ge1$, round $i$ requests $m=\floor{(\ell+h)/2}$, and
$\mathrm{upd}$ compares $s$ with $S(m)$ exactly as the bisection step does,
so $\sigma_{i+1}=\sigma^{(i)}$.  Hence the final state is
$\sigma_{n+3}=\sigma^{(n+2)}$ and the answer is $\mathrm{bin}(h_{n+2})$.
Since $N<2^n$ we have $h_0<2^{n+2}$ (for $N\ge1$, $2N<2^{n+1}$; for $N=0$,
$h_0=2<4$), so $h_0-N\le2^{n+2}$ and Proposition~\ref{prop:bisection} with
$k=n+2$ shows that $p=h_{n+2}$ is a prime with $N<p\le2\max(N,1)$.
\end{proof}

Lean: \lean{PrimeFinding.\allowbreak spec}, \lean{query\_value}, \lean{seq\_succ},
\lean{answer\_eq}, \lean{upper\_lt}, \lean{found\_spec}.

\begin{lemma}\label{mach:boundC}
For every word $w$ of length $n$ and every round $i<n+3$,
\[
  n\le\abs{\pi_i}\qquad\text{and}\qquad\abs{\pi_i}+2\le3(n+2),
\]
and all states $\sigma_i$ $(i\le n+3)$, all answers $F(\pi_i)$ and the
final answer have $O(n)$ bits.
\end{lemma}

\begin{proof}
The requested numbers are below $2^{n+2}$: $\rho=N<2^n$ in round $0$, and
in round $i\ge1$, by Lemma~\ref{mach:runC} and the invariant of
Proposition~\ref{prop:bisection}, $\rho=m<h\le h_0<2^{n+2}$.  Hence
$b(\rho)\le n+2$ and $\abs{\pi_i}=b(\rho)+n+2$ lies between $n$ and
$2n+4$, which gives both inequalities.  The states consist of
$\ell,h<2^{n+2}$ and $s\in\{0,S(N)\}$ with $S(N)\le N^2<2^{2n}$; the
answers are $\mathrm{bin}(S(\rho))$ with $S(\rho)\le\rho^2<2^{2n+4}$; and
the final answer is $\mathrm{bin}(h)$ with $h<2^{n+2}$.
\end{proof}

In the size measure of the formalization the states, the answers and the
final answer have size at most $4n+7$, $4n+9$ and $2n+5$, so the bounds of
Theorem~\ref{thm:adaptivecalls} hold with $a=10$ and $L=3$.  Lean:
\lean{PrimeFinding.\allowbreak request\_lt}, \lean{query\_bounds}, \lean{state\_size},
\lean{value\_size}, \lean{output\_size}, \lean{bounds}; the estimate
$S(N)\le N^2$ is \lean{primeSum\_le\_square}.

The zeros appended to the query words serve only the hypothesis
$n\le\abs{\pi_i}$ of Theorem~\ref{thm:adaptivecalls}, which compares the
cost $2^{X_A(\abs{\pi_i})}$ of a call with $2^{X_{AL}(n)}$.  That theorem
quantifies over all input words, and for a word $w$ ending in many zeros
the requested numbers have far fewer than $n=\abs w$ bits.  The zeros do
not change the requested value, and $\mathcal P_A$ computes
$S(\mathrm{val}(x))$ for every word $x$, not only for binary expansions, so
the answers are unaffected.

\begin{proof}[Proof of Theorem~C]
The maps $r,\sigma_0,\mathrm{qry},\mathrm{upd},\mathrm{fin}$ are
computable in polynomial time: they evaluate $\mathrm{val}$ and
$\mathrm{bin}$, add, halve and compare numbers of $O(n)$ bits, and append
$n+2$ zeros.  By Corollary~\ref{mach:steppedA} and
Lemma~\ref{mach:boundC}, Theorem~\ref{thm:adaptivecalls} applies with
$\mathcal P=\mathcal P_A$, $a=10$ and $L=3$.  It gives a \lean{TM2}
machine $M$ with finite alphabets and a constant $C$ such that for every
word $w$, $M$ outputs the final answer within
$\floor{C\cdot2^{C\abs w/\sqrt{\log_2(\abs w+2)}}}$ steps; by
Lemma~\ref{mach:runC} this answer is $\mathrm{bin}(p)$ for a prime $p$ with
$\mathrm{val}(w)<p\le2\max(\mathrm{val}(w),1)$.  For $w=\mathrm{bin}(N)$
the bound is $T_C(N)$, and the machine makes $b(N)+3$ calls to
$\mathcal P_A$: one for $S(N)$ and $b(N)+2$ for the midpoints.  For
$N\ge1$ the output is a prime in $(N,2N]$; for $N=0$ it is a prime in
$(0,2]$, that is, $2$.
\end{proof}

The output is specified by its properties.  The formal endpoint asserts
that for every $N$ there is a prime $p$ with $N<p\le2\max(N,1)$ such that
$M$ outputs $\mathrm{bin}(p)$ within $T_C(N)$ steps
(Section~\ref{sec:formal}); the machine is deterministic and $p$ is the
prime found by the bisection, but the statement does not refer to the
search.  Lean: \lean{AdaptiveWordQuery.\allowbreak machine\_TM},
\lean{PrimeFindingMachine.\allowbreak oracle\_calls}, \lean{findPrime\_spec},
\lean{primeFinding\_TM}, \lean{primeFinding\_TM\_all\_inputs}, and
\lean{PrimeIndependent.\allowbreak primeFinding\_time}.

\section{Formal verification}\label{sec:formal}

All statements of Sections~\ref{sec:engine}--\ref{sec:machines} that carry
a Lean name are proved in Lean~4, and the three main theorems are checked
against a specification that a reader can verify independently of the
proofs.  This section describes the specification, where each part of the
development lives, what has to be trusted, what was checked, and how to
reproduce the checks.  The source is public at
\url{https://github.com/6teamFurina/prime-algorithm}; the verified snapshot
is the release \texttt{v0.1-verified} (commit \lean{febd5a5}).  Later commits
on the default branch change only the announcement and the README; the
Lean sources are identical.

\subsection{The specification}\label{sec:spec}
The specification is a short file that imports only six modules of
Mathlib (real powers, logarithms and square roots, Turing machines,
\lean{Nat.bits} and the prime-counting function) and none of the
definitions of the proof.  It is \lean{MainResults.lean} in the directory
\lean{formal/independent/PrimeIndependent/}.  Without its documentation
comments it reads:
\begin{footnotesize}
\begin{verbatim}
namespace PrimeIndependent

def sumPrimes (N : ℕ) : ℕ :=
  ∑ p ∈ Finset.range (N + 1), if Nat.Prime p then p else 0

noncomputable def timeBound (C N : ℕ) : ℕ :=
  ⌊(C : ℝ) * (2 : ℝ) ^ ((C : ℝ) * (Nat.bits N).length /
    Real.sqrt (Real.logb 2 ((Nat.bits N).length + 2)))⌋₊

def Outputs (M : Turing.TM2ComputableAux Bool Bool)
    (x y : List Bool) (t : ℕ) : Prop :=
  Nonempty (Turing.TM2OutputsInTime M.tm (x.map M.inputAlphabet.invFun)
    (some (y.map M.outputAlphabet.invFun)) t)

def ExactPrimeSum : Prop :=
  ∃ (M : Turing.TM2ComputableAux Bool Bool) (C : ℕ),
    (∀ i, Finite (M.tm.Γ i)) ∧
    ∀ N : ℕ, Outputs M (Nat.bits N) (Nat.bits (sumPrimes N)) (timeBound C N)

def ExactPrimeCounting : Prop :=
  ∃ (M : Turing.TM2ComputableAux Bool Bool) (C : ℕ),
    (∀ i, Finite (M.tm.Γ i)) ∧
    ∀ N : ℕ, Outputs M (Nat.bits N) (Nat.bits (Nat.primeCounting N)) (timeBound C N)

def ExactPrimeFinding : Prop :=
  ∃ (M : Turing.TM2ComputableAux Bool Bool) (C : ℕ),
    (∀ i, Finite (M.tm.Γ i)) ∧
    ∀ N : ℕ, ∃ p : ℕ, p.Prime ∧ N < p ∧ p ≤ 2 * max N 1 ∧
      Outputs M (Nat.bits N) (Nat.bits p) (timeBound C N)

end PrimeIndependent
\end{verbatim}
\end{footnotesize}
Its definitions correspond to the statements of Section~\ref{sec:intro} as
follows.
\begin{itemize}
\item \lean{sumPrimes N} is $S(N)$, defined directly as a finite sum, and
\lean{Nat.primeCounting N} is Mathlib's $\pi(N)$.
\item Numbers are encoded by \lean{Nat.bits}: binary, least significant bit
first, with $0$ the empty list; so $(\lean{Nat.bits N}).\lean{length}=b(N)$.
\item \lean{timeBound C N} is $T_C(N)$ of \eqref{eq:TC}.
\item \lean{Outputs M x y t} is Mathlib's timed halting relation
\lean{TM2OutputsInTime} for the multi-stack machine \lean{M.tm}, started on
the input $x$ and halting within $t$ steps with exactly $y$ on the output
stack, all other stacks empty; the input and output alphabets are
translated by the bijections that are part of \lean{M}.
\item Each of \lean{ExactPrimeSum}, \lean{ExactPrimeCounting} and
\lean{ExactPrimeFinding} chooses one machine \lean{M} with finite stack
alphabets and one constant \lean{C} before quantifying over all
$N\in\N$, including $0$ and $1$.  In \lean{ExactPrimeFinding} the output is
constrained only by its properties: a prime $p$ with $N<p\le2\max(N,1)$.
\end{itemize}
The theorems \lean{PrimeIndependent.primeSum\_time},
\lean{primeCounting\_time} and \lean{primeFinding\_time} in
\lean{Solution.lean} prove these three propositions.  The first is obtained
from \lean{PrimeAlgorithm.PrimeSumMachine.primeSum\_TM\_all\_inputs} and the
identity \lean{sumPrimes\_eq} between \lean{sumPrimes} and the project's
\lean{primeSum}; the other two are the corresponding endpoints
\lean{PrimeCountMachine.primeCounting\_TM\_all\_inputs} and
\lean{PrimeFindingMachine.primeFinding\_TM\_all\_inputs}.  The file
\lean{Challenge.lean} states the three propositions with \lean{sorry} as
the statement side for Comparator; it is not imported by
\lean{Solution.lean}.

\subsection{Where each part is}\label{sec:layout}
Table~\ref{tab:layout} lists the parts of the development, with the
sections of this paper that they formalize.  In the release, the Lean
sources written for this paper consist of $96$ files with about $13{,}400$
lines and $1{,}400$ declarations: $62$ files ($8{,}448$ lines) in
\lean{formal/unified/PrimeAlgorithm}, $30$ files ($4{,}793$ lines) in
\lean{formal/bridge/EthFollowup} and $4$ files ($124$ lines) in
\lean{formal/independent}.  The formalization of \cite{A} and the library of
\cite{T1} are not copied; they are fetched at pinned revisions.

\begin{table}[htbp]
\centering\footnotesize
\begin{tabular}{>{\raggedright\arraybackslash}p{0.55\linewidth}>{\raggedright\arraybackslash}p{0.38\linewidth}}
\toprule
Location & Content \\
\midrule
\lean{formal/independent/PrimeIndependent/} & \lean{MainResults.lean}
(specification), \lean{Solution.lean} (the three endpoints),
\lean{Challenge.lean} (statements for Comparator); \lean{PrintAxioms.lean}
one level up \\
\lean{formal/unified/PrimeAlgorithm/} & \\
\quad \lean{RamanujanSum}, \lean{MoebiusPrimeIndicator}, \lean{DoubleRamanujan}
& Section~\ref{sec:formula} \\
\quad \lean{Cauchy*} & Section~\ref{sec:quadrature} \\
\quad \lean{SignedQuantization}, \lean{PhaseApproximation},
\lean{DyadicCauchy}, \lean{FixedCauchyPrimeSum}, \lean{CertifiedCauchy},
\lean{CertifiedPrimeSum}, \lean{CertifiedNumerator}, \lean{IntegerPrimeSum}
& Section~\ref{sec:rounding} \\
\quad \lean{CertifiedGenerator*}, \lean{CertifiedRaw*}, \lean{CertifiedSeries},
\lean{CertifiedNearest}, \lean{CertifiedGaussianRat},
\lean{CertifiedAnalytic*}, \lean{CertifiedIntegerPower}
& Section~\ref{sec:coefficients} \\
\quad \lean{IntegerKernelExpansion}, \lean{KernelSumExpansion},
\lean{PrimeWitnessReindex}, \lean{PrimeQueryExpansion},
\lean{IntegerPrimeQueryFinal}, \lean{CertifiedCoordinateBounds},
\lean{PrimeQueryBounds}, \lean{PrimeQueryEnumeration}, \lean{PrimeQueryPoly}
& Section~\ref{sec:network} \\
\quad \lean{PrimeQueryFinish}, \lean{PrimeMachineInput},
\lean{PrimeSumOracle}, \lean{PrimeSumMachine}; \lean{PrimeCount*},
\lean{CountQuery*}, \lean{CountWitnessReindex},
\lean{IntegerCountQueryFinal}; \lean{PrimeFinding*},
\lean{AdaptiveWordQueries}
& Section~\ref{sec:machines} \\
\lean{formal/bridge/EthFollowup/ModP/} & \lean{BatchNatQueries},
\lean{BatchCollect}: Section~\ref{sec:batches} \\
\lean{formal/bridge/EthFollowup/Primes/} & \lean{FourKernel*},
\lean{CountKernel*}, \lean{PhaseKernel*}, \lean{Coprime*},
\lean{LinearPadding}, \lean{WeightedNetworkBounds}:
Section~\ref{sec:network} and the padding of Section~\ref{sec:batches} \\
\lean{anthropics/formal-math} at \lean{16a5ce4} & the formalization of
\cite{A} (folder \lean{eth}): Theorem~\ref{thm:A} \\
\lean{xennygrimmato/eth-hamiltonicity} at \lean{4193596} & the library of
\cite{T1}: Lemma~\ref{lem:compile}, Definition~\ref{def:package},
Proposition~\ref{prop:onequery}, Theorem~\ref{thm:desc} \\
\lean{dependencies.lock.json} & all pinned revisions, including Mathlib
at \lean{0df444a}; toolchain Lean~4.33.1 \\
\lean{verification/} & the records of the checks described below \\
\lean{scripts/} & build, verification and reproduction scripts \\
\bottomrule
\end{tabular}
\caption{Layout of the release \texttt{v0.1-verified}.}
\label{tab:layout}
\end{table}

\subsection{Correspondence}
Every result of Sections~\ref{sec:engine}--\ref{sec:machines} is followed in
the text by the names of the Lean declarations that prove it; all of them
were checked against the release.  Table~\ref{tab:corr} lists the
principal ones.
\begin{table}[htbp]
\centering\footnotesize
\begin{tabular}{ll}
\toprule
Statement & Lean declaration \\
\midrule
Theorem A & \lean{PrimeIndependent.primeSum\_time} \\
Theorem B & \lean{PrimeIndependent.primeCounting\_time} \\
Theorem C & \lean{PrimeIndependent.primeFinding\_time} \\
Proposition~\ref{prop:four} & \lean{DoubleRamanujan.primeSum\_phase} \\
Proposition~\ref{prop:stability} & \lean{DoubleRamanujan.phaseSum\_round} \\
Lemma~\ref{lem:bezout} & \lean{CoprimeNode.residue\_coprime\_iff} \\
Theorem~\ref{thm:quad} & \lean{Cauchy.cauchyApprox\_error} \\
Theorem~\ref{thm:factor} & \lean{CertifiedCauchy.primeEvaluate\_accuracy} \\
Corollary~\ref{cor:rounding} & \lean{CertifiedPrimeSum.primeSum\_all\_inputs} \\
Equation~\eqref{eq:integerround} & \lean{IntegerPrimeSum.integerResult\_eq\_primeSum} \\
Theorem~\ref{thm:generator} & \lean{CertifiedGenerator.generate\_certified} \\
Theorem~\ref{thm:batch} & \lean{NatBatchQuery.machine\_TM} \\
Corollary~\ref{cor:padding} & \lean{NatBatchQuery.machine\_TM\_linear\_input} \\
Theorem~\ref{thm:adaptivecalls} & \lean{AdaptiveWordQuery.machine\_TM} \\
Proposition~\ref{prop:queries} & \lean{IntegerPrimeQueryFinal.integerPrimeSum\_eq\_queries} \\
Proposition~\ref{prop:bijection} & \lean{FourKernel.descriptor\_count} \\
Lemma~\ref{lem:intervalsum} & \lean{PrimeFinding.primeSum\_lt\_iff} \\
Machine for Theorem A & \lean{PrimeSumMachine.primeSum\_TM\_all\_inputs} \\
Machine for Theorem B & \lean{PrimeCountMachine.primeCounting\_TM\_all\_inputs} \\
Machine for Theorem C & \lean{PrimeFindingMachine.primeFinding\_TM\_all\_inputs} \\
\bottomrule
\end{tabular}
\caption{Principal statements and their Lean declarations.}
\label{tab:corr}
\end{table}

\subsection{What has to be trusted}
A reader who accepts the checks below needs to trust only: the Lean kernel
(the proofs were checked by two independent kernels); the three axioms
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}, on which
the three endpoints depend and no others; and the specification of
Section~\ref{sec:spec}, together with the Mathlib definitions it uses
(\lean{Nat.Prime}, \lean{Nat.primeCounting}, \lean{Nat.bits},
\lean{Turing.TM2ComputableAux}, \lean{Turing.TM2OutputsInTime} and the real
functions in \lean{timeBound}).  Everything else, including the
formalization of \cite{A}, the library of \cite{T1} and all the definitions
used in the proofs, is checked and need not be trusted.  In particular the
descriptions of these intermediate objects in this paper are expository:
an inaccuracy in them could not invalidate Theorems~A--C.

\subsection{The checks that were run}
The three endpoints were checked in a fresh, isolated directory as follows
(record \lean{verification/original/}, run
\lean{72ea63e4-8e5d-42d1-8468-2df02d7b3647}).
\begin{enumerate}
\item \emph{Source build.}  All dependencies were exported at the pinned
revisions with no compiled proof artifacts (\lean{.olean}, \lean{.ilean}),
and the whole closure was built from source with Lean~4.33.1 and all proof
caches disabled: the $8{,}312$ modules of Mathlib, the default targets of
\cite{A} and the project's endpoints.  The pinned Lean binary release with
its bundled \lean{Init}, \lean{Lean}, \lean{Std} and \lean{Lake} served as
the bootstrap toolchain; the compiler itself was not rebuilt.
\item \emph{Fresh replay.}  \lean{leanchecker --fresh} replayed the
complete import closure of \lean{PrimeIndependent.Solution} into a new
environment.
\item \emph{Comparator.}  Comparator compared the statements of
\lean{Challenge.lean} with the proved declarations, with no definitions
open to replacement, allowed only the three axioms above, and had the
exported proofs accepted both by the Lean kernel and by the independent
kernel nanoda.
\end{enumerate}
The first source build was made when only Theorems~A and~B had independent
statements; the final run reused its source-built dependencies,
incrementally built the third statement and its proof, and repeated steps
2 and 3 for all three endpoints.  For the release, the $96$ Lean files were
compared with the verified sources and found unchanged, and an ordinary
build with a recursive axiom audit was repeated
(\lean{verification/release/}).  All of these checks ran on one machine
(macOS).  Independent reproduction on another machine is welcome.

\subsection{Reproducing the checks}
The release contains scripts for both levels of checking.  An ordinary
build and axiom audit, using the official pinned Mathlib cache, needs Git,
Python~3.9 or newer, a C compiler and \lean{elan}:
\begin{footnotesize}
\begin{verbatim}
git clone https://github.com/6teamFurina/prime-algorithm.git
cd prime-algorithm
git checkout v0.1-verified
python3 scripts/bootstrap.py --cache
python3 scripts/verify.py
\end{verbatim}
\end{footnotesize}
Omitting \lean{--cache} builds all dependencies from source.  The full
independent reproduction (source-only export, build from source without
caches, fresh replay, and Comparator with both kernels) is
\begin{footnotesize}
\begin{verbatim}
python3 scripts/reproduce.py
\end{verbatim}
\end{footnotesize}
which can take an hour or more and writes its records under
\lean{verification/local/}.  Its stages can also be run one by one
(\lean{prepare\_verification\_tools.py}, \lean{prepare\_independent.py},
\lean{build\_independent.py}, \lean{replay\_independent.py},
\lean{check\_independent.py}, \lean{report\_independent.py}).  The
dual-kernel stage runs the checkers in a macOS Seatbelt sandbox and is
tested on macOS only; the ordinary build also runs on Linux.

\subsection{Verification of the general theorem}
The development checkout extends the tagged release with a proof of
Theorem~\ref{thm:general} in \lean{AdmissibleTheorem.lean}.
The hypotheses give polynomial-time generators for the analytic tables and
for the arithmetic description of the summation domain.  The proof supplies
the query generator, proves its exact counting identity, and obtains the
time bound on the original binary input.  The four machine statements in
\lean{AdmissibleCorollary.lean} cover the three parts of
Corollary~\ref{cor:general}, including both outputs in part~(2).
The development checkout provides the following commands for the Lean
build and its recursive axiom report.
\begin{footnotesize}
\begin{verbatim}
./scripts/unified_lake build PrimeAlgorithm.AdmissibleCorollary
./scripts/unified_lake env lean ../../formal/Section10Audit.lean
\end{verbatim}
\end{footnotesize}
The independent specification and dual-kernel checks described above
cover the three main theorems of the tagged release.

\subsection{Other statements}
Corollary~\ref{cor:interval} follows from Theorem~A by two runs of its
machine but is not a separate endpoint.  The remark on faster engines in
Section~\ref{sec:remarks} remains a paper argument.  The mathematical arguments
of Sections~\ref{sec:engine}--\ref{sec:machines} are written to follow the
formal proofs; where a step is only sketched, the cited Lean declarations
contain the full argument.

\section{Generalization and open problems}\label{sec:remarks}

\begin{remark}[Why linear size]
The exponent in Proposition~\ref{prop:onequery} depends on the number of
shared bits of one system, so the reduction must keep that number linear in
$\beta$.  This is why the logarithm is not computed by a circuit inside the
network: it is replaced by $O(\beta)$ rational kernels of constant
arithmetic complexity, whose linear combination is formed outside.  The
same reason forces the input to the engine to be padded only linearly.
\end{remark}

\subsection{A general theorem}\label{sec:general}
The proofs of Theorems~A and~B use three features of the sums they
evaluate: the summation runs over the solutions of an arithmetic
description of constant size; the weight is a product of a bounded number
of the variables; and each summand is a product of a bounded number of
values of analytic functions at ratios of variables in $[1,2]$.  We state
the corresponding general result.  Throughout, $\beta=b(N)+1$.

\begin{definition}\label{def:admfamily}
A sequence $(h_j)_{j\ge0}$ of functions is \emph{admissible} if there is a
constant $c$ such that every $h_j$ is analytic on a neighbourhood of $D_R$
with $\abs{h_j}\le2^{c(j+1)}$ on $D_R$, and for all $\beta'$ and $j\le\beta'$
a certified table for $h_j$ at precision $\beta'$
(Definition~\ref{def:table}) can be computed from $\beta'$ and $j$, given
in unary, in polynomial time.  A single function is admissible if the
constant sequence is.
\end{definition}

By Lemma~\ref{lem:three} and the proof of Theorem~\ref{thm:generator}, the
sequences $(L_j)_{j\ge0}$ and $(I_j)_{j\ge1}$ (extended by $I_0=I_1$) and
the function $E$ are admissible: the generator of Section~\ref{sec:coefficients}
works at any precision $\beta'$ for every $j\le\beta'$.

\begin{definition}\label{def:admsum}
\emph{Admissible sum data} consist of constants $c,k,r$ and:
\begin{enumerate}
\item for each $N$, a leveled arithmetic description $D_N$
(Section~\ref{sec:packages}), computable from $N$ in polynomial time, with
all objects at level~$0$, with at most $c$ variables, products, chains and
comparisons, well formed at every size, such that all variables of every
solution are below $2^{c\beta}$ and every solution is determined by its
first $r$ variables; we write $V_N\subseteq\N^r$ for the set of these
$r$-tuples and $x_s(v)$ for the variables of the solution with
first variables $v$;
\item a weight $\omega(v)=\prod_{t\in T}x_{s_t}(v)$ for a fixed finite
list $(s_t)_{t\in T}$ of variable indices (possibly empty);
\item for $i=1,\dots,k$ an admissible sequence $(h^{(i)}_j)_j$ and an
\emph{evaluation rule}, which is either (a) a pair of variable indices
$(s,s')$ with $1\le x_{s'}\le x_s\le2x_{s'}$ on every solution, giving the
point $a_i/q_i=x_s/x_{s'}$ and the index $j_i=0$; or (b) one variable index
$s$ with $x_s\ge1$ on every solution, giving $j_i=\floor{\log_2x_s}$ and the
point $x_s/2^{j_i}$.
\end{enumerate}
The \emph{admissible sum} is
\[
  F(N)=\sum_{v\in V_N}\omega(v)\prod_{i=1}^kh^{(i)}_{j_i(v)}
  \Bigl(\frac{a_i(v)}{q_i(v)}\Bigr).
\]
\end{definition}

\begin{theorem}\label{thm:general}
Let $F=F_1+\dots+F_u$ be a sum of a fixed number of admissible sums, with
$F(N)\in\Z$ for every $N$.  Then there
are a machine $M$ and a constant $C$ such that for every $N\in\N$, on input
$N$ the machine $M$ halts within $T_C(N)$ steps with output $F(N)$ (in a
fixed binary encoding of integers).
\end{theorem}

\begin{proof}
We follow Sections~\ref{sec:rounding}--\ref{sec:machines}; only the
constants change.  It suffices to treat each $F_i$ as below and to collect
the queries of all of them in one batch, adding the error bounds.  Let $H=2^{c(c\beta+1)}$, which bounds every function
$h^{(i)}_j$ with $j\le c\beta$ on $D_R$, and work at precision
$\beta'=C_1\beta$ for a constant $C_1\ge c$ chosen below.  Certified tables
at precision $\beta'$ for all $h^{(i)}_j$ with $j\le c\beta$ are computed in
polynomial time by admissibility.

\emph{One factor.}  The three steps of the proof of
Theorem~\ref{thm:factor}, with $H$ in place of $H_h$ and without the
inequalities that used $H_h\le\beta+2195$, give for every $h$ with
$\abs h\le H$ on $D_R$ and every $y\in[1,2]$
\[
  \abs{\mathcal F_{P,R}(y)-h(y)}\le49H\Bigl(\frac67\Bigr)^{M_{\beta'}}
  +(8+32H)\frac2{2^{p_{\beta'}}}+(H+1)\frac2{2^{t_{\beta'}}}
  \le C_0(H+1)\,2^{-7\beta'}
\]
for an absolute constant $C_0$, since $(6/7)^{M_{\beta'}}\le2^{-7\beta'}$.

\emph{Exact rounding.}  Each factor has absolute value at most $H$ and
each approximation is within $\delta=C_0(H+1)2^{-7\beta'}\le1$ of it, so
telescoping as in Lemma~\ref{lem:fourfactor} bounds the error of a product
of $k$ factors by $k(H+1)^k\delta$.  There are at most $2^{rc\beta}$ terms
and $\omega\le2^{\abs Tc\beta}$, so the total error is at most
$2^{c_1\beta}2^{-7\beta'}$ for a constant $c_1$, which is less than
$\frac12$ once $7C_1>c_1$.  Since $F(N)$ is an integer, rounding the real
part of the approximation gives $F(N)$.

\emph{Queries.}  By Lemma~\ref{lem:kernel} every evaluator lies in
$s^{-1}\Z[i]$.  Split $V_N$ into bins according to the indices $j_i$ of
the rules of kind (b), at most $(c\beta+1)^k$ bins, each cut out by the
comparisons $2^{j_i}\le x_s<2^{j_i+1}$.  Lemma~\ref{lem:components} and
Lemma~\ref{lem:partition}, for $k$ factors instead of four, write the
numerator of the approximation as an integer combination of at most
$(c\beta+1)^k(2M_{\beta'})^k2^k$ counts, with coefficients computed from the
tables in polynomial time.

\emph{One query.}  The description of a query is $D_N$ together with the
comparisons of its bin, one block of $15$ variables per factor as in
Table~\ref{tab:vars}, whose inputs are pinned to the parameters
$U,\abs V,2^{p_{\beta'}},2^{t_{\beta'}}$ and to the variables or constants
$q_i,a_i$, and one multiplicity variable $w_t<x_{s_t}$ for each $t\in T$.
The proof of Proposition~\ref{prop:bijection} applies without change: the
number of solutions is $\sum_v\omega(v)\prod_i\kappa_i(v)$ over the bases
of the bin with the prescribed sign pattern.  The description has constant
size with all objects at level~$0$, so it is spread with a constant
$c_S$; it is well formed; and all variables have $O(\beta)$ bits.
Theorem~\ref{thm:desc} gives a counting package, and a linear padding of
the input makes the box and the query words fit, as in
Section~\ref{sec:bitbounds}.

\emph{The machine.}  The queries form a non-adaptive batch, and the proof
of Theorem~A (Lemmas~\ref{mach:correctA} and~\ref{mach:boundA}, then
Theorem~\ref{thm:batch} and Corollary~\ref{cor:padding}) applies.
\end{proof}

The Lean theorem \lean{admissible\_sums\_TM} takes the finite family of
sums, their arithmetic descriptions and the integrality of their total.
The proof constructs the descriptions of individual queries and proves
that their solution counts give the numerator used for rounding.

\begin{corollary}\label{cor:general}
Each of the following functions of $N$ is computed by a deterministic
machine in $2^{O(b/\sqrt{\log b})}=N^{o(1)}$ steps.
\begin{enumerate}
\item $\sum_{p\le N}f(p)$ for a fixed polynomial $f\in\Z[t]$.
\item $\pi(N;q,a)$ and $\sum_{p\le N,\,p\equiv a\ (q)}p$ for fixed integers
$q\ge1$ and $a$.
\item The Mertens function $M(N)=\sum_{d\le N}\mu(d)$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By linearity it suffices to treat $f(t)=t^e$.  The data of
Sections~\ref{sec:formula} and~\ref{sec:network}, with the weight $n$
replaced by $n^e$ ($e$ copies of the variable $n$ in $T$), give
$F(N)=\sum_{p\le N}p^e$, by Lemma~\ref{lem:indicator} and the proof of
Proposition~\ref{prop:four}; the two branches $d=1$ and $d\ge2$ of
Section~\ref{sec:network} give two admissible sums whose total is
$F(N)$.  The rules are of kind
(b) for $m/2^{j_M}$ and $n/2^{j_N}$, with the families $(L_j)$ and
$(I_j)$, and of kind (a) for $(n+x)/n$ and $(d+y)/d$, with $E$.
(2) Add a variable $z$ and the chain $n=qz+a'$ with $0\le a'<q$,
$a'\equiv a\pmod q$.
(3) $M(N)=1+\sum_{2\le d\le N}\mu(d)$ for $N\ge1$, and by
Lemma~\ref{lem:ramanujan} the sum is $\sum_{2\le d\le N}\sum_{x\in\Units(d)}
\e(x/d)$.  Take the variables $d$, $x$, $d+x$ and the B\'ezout pair of
Lemma~\ref{lem:bezout}, no weight, and one factor $E$ with the rule of kind
(a) for $(d+x)/d$.  No logarithm is needed.
\end{proof}

\subsection{Open problems}

\emph{Polynomial time.}  Theorem~C settles the weak form of the Polymath4
problem.  The strong form, to find deterministically a prime of $k$ digits
in time polynomial in $k$, remains open, as does the computation of
$\pi(N)$ in time polynomial in $\log N$.  Within our approach the running
time is the cost of the counting engine (see the last problem below), so
polynomial time would need an engine that runs in polynomial time on the
packages used here.  For comparison, a polynomial-time pseudodeterministic
construction of primes, valid for infinitely many lengths, is known
\cite{CLORS}.

\emph{The constant $C$.}  The constant $C$ in Theorems~A--C is not
extracted.  It depends on the constants of the engine (the constants
$C_0$, $a$ and the levels of Theorem~\ref{thm:A}) and on those of the
reduction, among them the network constant $2^{22}\cdot132$, the padding
factor $2049$ and the number $32\cdot370^4(\beta+2)^6$ of queries.  Give an
explicit $C$, or an explicit $N_0$ such that $T_C(N)<N^{1/2}$ for all
$N\ge N_0$.  Even a moderate $C$ gives an astronomical $N_0$: ignoring the
factor $C$ in front, $T_C(N)<N^{1/2}$ requires
$C\,b/\sqrt{\log_2(b+2)}<b/2$, that is $b+2>2^{4C^2}$, so
$N_0\approx2^{2^{4C^2}}$.

\emph{Faster counting engines.}  The reduction uses the algorithm of
\cite{A} only through Proposition~\ref{prop:onequery}, on packages whose
input words have length linear in $b(N)$.  Suppose an engine computes
$Q(w,\pi)$ for every counting package within time $T(\abs w)$, where $T$
is non-decreasing and $T(n)\ge n$.  The proofs of
Section~\ref{sec:batches} and Section~\ref{sec:machines} then give
Theorems~A--C within $\mathrm{poly}(b)\cdot T(Lb)$ steps for a constant $L$.
For instance, an engine with $T(n)=2^{O(n/\log n)}$ would give
$N^{O(1/\log\log N)}$, and one with $T(n)=2^{n^{1-\varepsilon}}$ would give
$2^{O((\log N)^{1-\varepsilon})}$.  Is there an engine for counting
packages that is faster than $2^{O(n/\sqrt{\log n})}$?

\subsection*{AI assistance}
Generative AI tools were used extensively in this work.  GPT~6 Astra
assisted in developing the algorithmic constructions that connect the
counting engine of \cite{A} to the prime-sum, prime-counting and
prime-finding results.  GPT~6 Astra and Claude Fable~5.2 played the main
role in the Lean~4 formalization.  AI also assisted in the writing process of the paper. The author takes full
responsibility for the content of the paper.  The correctness of
Theorems~A--C rests on the formal verification described in
Section~\ref{sec:formal} rather than the natural language exposition of the paper.

\end{document}